\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{The cost of eliminating guesses in pebbling}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  A white pebble lets us use an answer before we have checked it. How much
memory can this save? On a graph of depth at most \(D\), a play in \(s\)
places can be simulated without guesses at a memory cost larger by a factor
of at most a constant times \(\min\{s,\log(2D)/\log\log(4D)\}\). This bound
is sharp when indegree is unrestricted. In particular, a quadratic separation
requires more than polynomially many vertices in the space with guesses.

What if we give the simulator enough space to finish? One graph can still
force superpolynomial time across a range of larger space budgets. We give
matching time bounds up to constants in the exponent. The upper bound uses
a property of a crowded computation. Any path that goes around it takes
up space the computation needs. The lower bound makes one row of data expensive
to revisit. It also separates two kinds of algebraic proofs, even when
the faster proof has just two terms per line.

Giving each fact two possible witnesses removes the degree limit from the
separation. On minimally unsatisfiable formulas with at most three literals
per clause and three occurrences per variable, resolution has linear-length
proofs of width three. Polynomial calculus has linear-size proofs of degree
at most four. Yet monomial calculus over any field needs \(2^{\Theta(n/\log n)}\)
distinct sets of variables in its monomials, where \(n\) is the number
of variables. The same exponent is an upper bound for every formula with
a resolution refutation of linear total literal count, even with wide lines.

\end{abstract}

\section{How much can a guess save?}\label{how-much-can-a-guess-save}

A program makes four requests for two rows of data:

\[                         A,\quad B,\quad A,\quad B.\]

There is room for one row besides the answers. If the requests are independent,
we can reorder them. Load \(A\) once, serve both requests, then do the
same for \(B\).

Now make each request return a value. The next request must read that value
\textbf{before} it can read its row. With no guesses, the second use of
\(A\) must wait for the first use of \(B\). Do we really have to load \(A\)
twice?

Try the following schedule. Load \(A\) and answer the first request. Guess
the answer to the second request. That lets us answer the third while we
still have \(A\). Now replace \(A\) by \(B\). We have both the first and
third answers, so we can check the second and compute the fourth. Each
row was loaded just once.

This small example leaves two loopholes. Perhaps we could save just the
useful part of \(A\). Perhaps we could start work on a later request, leave
it half finished and return to it cheaply. Our lower bound has to defeat
both strategies. That is the time question.

First consider space. A guess occupies memory until we can check it. If
a computation fits in memory with guesses, how much more memory would we
need to run it without them?

\subsection{The rules of the game}\label{the-rules-of-the-game}

Think of a vertex as one value and its parents as the values needed to
compute it. Use a finite directed acyclic graph with a unique sink. A pebble
occupies one place in memory. An empty vertex can receive a black pebble
if all its parents have pebbles of either color. We can erase a black pebble
whenever we wish.

A white pebble reverses the obligation. We may place it freely, but to
erase it we must have pebbles on all its parents. In the example, we guess
the answer to the first request for \(B\) so that the second request for
\(A\) can go ahead. Checking that answer later means bringing its parents
together.

Each move places or erases one pebble. No vertex holds two. We start empty
and finish with just a black pebble on the sink. Space is the largest number
present at once. Write \(W\) for the least space with both colors and \(B\)
for the least with black alone. The letter \(s\) denotes the allowance
for a supplied two-color play. It may exceed \(W\). All logarithms are
binary.

\subsection{Space needed to finish}\label{space-needed-to-finish}

\textbf{Theorem.} For longest directed path length \(D\) in vertices put

\[                 f(D)=\frac{\log(2D)}{\log\log(4D)} .\]

There is a black play using \(O(s f(D))\) space and \((2D)^{O(s)}\) moves.
No degree or time hypothesis is needed. The bound counts moves in the play.
Finding the input play and constructing a schedule are separate tasks.

Thus \(B=\Omega(s^2)\) requires \(\log(2D)=\Omega(s\log(2s))\). Indeed
first \(\log(2D)=\Omega(s)\), then the denominator is \(\Omega(\log(2s))\).
Taking \(s=W\) answers Open Problem 8 in Nordstr{\"o}m\textquotesingle s survey~\cite{Survey}
negatively. In such a separation the number of vertices exceeds every fixed
polynomial in \(W\), or equivalently in \(B\). The Kalyanasundaram-Schnitger
examples on \(s^{O(s)}\) vertices therefore have optimal order in the exponent.

The classical upper bound is quadratic in \(s\) whether or not depth is
limited. Combining the two bounds gives the exact order of the worst black
space at depth at most \(D\ge2\) and allowance \(s\ge2\):

\[                       \Theta(s\min\{s,f(D)\}).\]

The lower bound here allows arbitrary indegree. If we ask only for the
largest ratio at a given depth, indegree two and total degree three
already suffice, even with one-pass witnesses for both prices.
The \hyperref[sharpness-with-two-independent-parameters]{sharpness argument}
explains the distinction.

\subsection{Time needed to finish}\label{time-needed-to-finish}

Use a separate clock for time. Count placements, including repeated ones.
Erasures add at most as many moves. Fix a budget \(T\) of placements with
guesses. Even a graph with few vertices might be played for much longer,
so a vertex bound cannot simply replace \(T\).

For a concrete comparison, take \(T=n\) and \(s=\lfloor n^{1/3}\rfloor\).
On \textbf{one} graph of total degree three the guessing player places
each vertex just once. Here is what happens without guesses.

\begin{itemize}

\item
  To finish at all takes memory of order \(s\log n/\log\log n\).
\item
  Even \(s\log^2 n\) places still require \(2^{\Theta(\log^2 n/\log\log n)}\) placements.
\item
  Give the player \(s n^\epsilon\) places instead. Polynomial time suffices for every fixed \(\epsilon>0\).
\end{itemize}

The upper bounds cover every graph admitting the two budgets. The \hyperref[how-much-repetition-does-a-black-simulation-need]{full simulation theorem}
gives the interpolation. Write \(X=T/s\) for the number of full memories
the play could fill and \(y=S/s\) for the factor by which we enlarge memory.
For \(2\le s\le T\) and \(y\ge C\min\{s,f(X)\}\), the logarithm of twice
the worst minimum black time has order

\[       \log(2T)+\frac{\log(2s)\log(2X)}{\log(2y)}.\]

The first term matters. Once \(S\ge T\), we can simply store everything.

The examples use one graph per pair \((s,T)\) for all these choices of
\(S\). We obtain total degree three when \(T\ge s^3\).

Why a product of logarithms? Think of the second term as the number of
levels, roughly \(\log(2X)/\log(2y)\), times the logarithm of the work
repeated at each level. The first term keeps track of the cost of visiting
the vertices even if there is no repetition.

A slow simulation alone could reflect a poor choice of algorithm. Here
\textbf{every} black schedule pays. The \hyperref[earlier-time-bounds]{comparison with earlier time bounds}
explains why enlarging the simulator\textquotesingle s space and keeping
the original play short matter simultaneously.

\subsection{Two ways to use the same missing value}\label{two-ways-to-use-the-same-missing-value}

\textbf{To force repetition, make the missing value cheap to guess.} In
the four requests above replace each row by the outputs of another computation
of the same kind. Require each request to read every earlier local output
before reading its row. With guesses we can do all the requests for one
row while we have it. Without guesses the first completions must occur
in order.

Why is this robust to saved work? Give each request a private sequence
of reads. A saved partial read can help that request, but cannot finish
the others. Divide the requests into rounds, each visiting every row once.
At the start of a round, few rows can have much work saved in them. A positive
fraction of requests therefore force fresh computations in distinct rows.
This is the step that lets the cost multiply down \hyperref[a-tree-of-repeated-requests]{the tree}.

An algebraic proof can keep the \emph{conditional} answer instead. If the
missing state is true, the output is true. We show how to discharge these
conditions one by one.

On the resulting Horn formulas, resolution and polynomial calculus have
linear proofs in the original space up to constants. Even degree three
and two terms per line suffice in polynomial calculus.

Monomial calculus permits multiplication by a variable only on a monomial
or a monomial times an input axiom. On the same formulas it can require
superpolynomial size even at degree \(s\log^2 n\). The \hyperref[the-cost-of-eliminating-guesses-in-algebraic-proofs]{proof simulation}
isolates the extra multiplications. The lower bound is on monomial calculus
alone.

Why keep a degree cap at all? We can \hyperref[when-the-degree-limit-disappears]{remove it}
on a different family. Give every fact two possible witnesses, so that
holding \(k\) facts implies one of \(2^k\) patterns. Each choice gets its
own computation. Averaging over choices charges each proof support at most
once. This converts the peak memory of the computation into an exponential
size bound.

\textbf{To save space, find out what a guess has already paid for.} Suppose
we cut a play into ten parts and save the memory contents at each cut.
We may have paid for nine full memories. The proof below uses a different
rule.

If a piece needs nearly all the memory, then very few independent paths
can go around it. We can afford to block those paths. If a piece leaves
much memory unused, that slack pays for its own separators. The same observation
lets us \hyperref[cut-where-the-computation-is-cheap]{cut only at cheap positions}
when we know a collection of memory budgets instead of just a peak.

For the space bound, follow the cuts through
\hyperref[depth-accounting]{Section 4}. The next section shows why
the depth matters. The \hyperref[cut-where-the-computation-is-cheap]{time bound}
uses the same cuts at selected moments. The
\hyperref[the-cost-of-eliminating-guesses-in-algebraic-proofs]{algebraic application}
asks which of these savings survive when a proof stores equations.

We begin with space. A balanced binary cut would cost a full memory at
every level. Even counting levels by depth rather than by play length would
give only \(O(s\log(2D))\). To save the last factor of \(\log\log(4D)\)
we must make many cuts for the cost of a constant number. What exactly
does a cut have to preserve?

\section{Turn a play into intervals}\label{turn-a-play-into-intervals}

A value may be computed, erased and computed again. If we give it one interval
stretching from the first use to the last, we charge memory while it is
absent. Instead give each stay in memory a fresh name.

Make a vertex for each pebble lifetime in a successful play. Give it the
integer interval of configurations in which it is present. For each black
placement take the parent pebbles just after placement. For each white
removal take those just before removal.

Draw edges from the indicated parent lifetimes to the lifetime being checked.
Every edge projects to an original edge, so the resulting graph has depth
at most \(D\). At most \(s\) intervals cover any position. Each vertex
and \textbf{all} its parents cover a common position.

A black play computing the final lifetime projects to the original graph.
Hold a pebble on a vertex whenever any copy is held. The first placement
has all original parents. Suppress redundant moves. Projection does not
increase space. For several sinks held at the end, request their final
lifetimes together. For visiting a sink, request any one of its lifetimes,
including a checked white guess. Hence the following lemma suffices.

\subsection{Compute a whole set together}\label{compute-a-whole-set-together}

A separator vertex may have many parents. Computing them one at a time
while holding the ones already computed would introduce a charge for their
number at every level. They have something in common. They were all present
at one instant. We will answer any request for values that once coexisted.

Let \(H\) be any finite acyclic graph with nonempty integer intervals on
a finite line of positions. A bag consists of all vertices whose intervals
contain a given position. Suppose each vertex belongs to some bag together
with all its parents. Let \(w\) bound bag size and \(D\) bound depth. We
may restrict to any induced subgraph, retaining the full interval of every
remaining vertex.

\textbf{Interval lemma.} Any subset of a single bag can be computed in
black space \(O(w f(D))\) and \((2D)^{O(w)}\) moves, from empty to just
that subset.

\textbf{Separator rule.} Set aside one place per member of a vertex set
\(S\). Suppose in \(H-S\) every bag subset together with all its ancestors
is contained in an induced subproblem of cost at most \(P\) for this task.
The subproblem can depend on the subset. Then the cost in \(H\) is at most
\(|S|+P\).

Compute \(S\) in topological order. For each member its parents outside
\(S\) are one bag subset. Compute them together, restricting the subproblem
play to their ancestors in \(H-S\), including the requested parents themselves.
Every missing parent needed belongs to \(S\) and has already been computed.
Place the member and clear the temporary values. The new member fits within
the \(|S|\) reservation even at placement.

With \(S\) held, compute the requested remaining subset the same way and
clear unneeded members of \(S\). No recursion adds the number of parents
to the space bill.

\subsection{Two kinds of time interval}\label{two-kinds-of-time-interval}

Draw the play from left to right. A dependency can run to the right when
a parent is computed first, or to the left when a guess is checked later.
We must intercept paths travelling either way. If this costs too much,
we will use the paths themselves to measure how much work can remain.

Fix an integer \(r\ge1\). A band is a nonempty segment of positions. A
directed path spans a band if the union of its intervals covers the band.
A single vertex is allowed. The union is consecutive since adjacent intervals
intersect. Call a band thick if there are \(r\) vertex-disjoint spanning
paths in the current graph.

\textbf{Thin bands can be blocked.} For a band that is not thick, fewer
than \(2r\) vertices suffice to hit every spanning path. Let \(L,R\) be
the bags at the endpoints. There are fewer than \(r\) disjoint paths from
\(L\) to \(R\) and likewise in reverse. Apply directed Menger separately
in both directions with terminal deletion allowed. Equivalently split every
vertex, including terminals, by a unit capacity edge and give the other
arcs infinite capacity.

An interval in both bags gives a one-vertex path. Every spanning path contains
a subpath in one direction or the other. Use the union of both cuts. For
\(r=1\) this costs zero.

\textbf{Thick bands have short covers.} At most \(rD\) vertices suffice
to cover every position of the band at least \(r\) times. Use the vertices
of the paths. Keep this cover available for accounting even if we later
delete the vertices themselves.

\section{A row of narrow cuts}\label{a-row-of-narrow-cuts}

Suppose each cut can be blocked by \(K\) vertices. Blocking \(m\) cuts
separately would cost \(mK\) places. We can pay this on a part that already
saved \(mK\) places. What can we do at a part that needs almost the full
budget?

Consider a position with only two free places. Three disjoint paths cannot
all pass that position outside the computation occupying it. Two paths
might. This is the source of the \(r-1\) in the next bound. The subtle
point is the word \emph{outside}. A path could enter the computation and
use one of its occupied places. We will set aside the entrances we actually
need before counting paths.

Let \(G\) be a DAG with intervals as in the interval lemma, of bag size
at most \(u\). Take \(m\) disjoint bands \(B_1,\ldots,B_m\) in order. For
each \(i\) let \(S_i\) be a set of at most \(K\) vertices meeting \(B_i\)
that hits every directed path spanning \(B_i\). These sets may overlap.
The thin-band argument gives such sets, since a spanning path has a spanning
subpath all of whose intervals meet the band. Indeed take a shortest subpath
between opposite endpoint visits.

\textbf{Counting space and time together.} Reserving a separator increases
space by addition but can multiply the number of calls. Taking a logarithm
lets us use one bound for both.

Fix \(\lambda\ge1\) with \(m+1\le 2^{4\lambda}\) and take \(K\ge1\). Define
the price of a schedule with \(p\) placements as

\[       \max\{\text{space},\,\log_2(1+p)/\lambda\}.\]

The price of a request is the least price of a black schedule from empty
to just that request. Restriction cannot raise price.

Why take one plus the number of placements? A separator of size \(a\) needs
at most \(a+1\) calls, each of price at most \(P\), and \(a\) placements
of its own. The extra one pays for the last call:

\[ \begin{aligned}
 1+p&\le 1+a+(a+1)(2^{\lambda P}-1)\\
    &=(a+1)2^{\lambda P}\\
    &\le 2^{\lambda(P+a)}.
 \end{aligned}\]

The last step uses \(a+1\le 2^a\) and \(\lambda\ge 1\). Space grows by
at most \(a\) too. Thus a separator adds at most its size to the price.

Write \(S=\bigcup_i S_i\). For a bag subset \(Q\) of \(G-S\), let \(A(Q)\)
be its ancestors there, including \(Q\). The local price of \(Q\) is its
price in the graph induced on \(A(Q)\). Suppose every local price is at
most \(H\), where \(H\ge mK\). Fix an integer \(r\ge1\). Suppose also that
the local price is at most \(H-mK\) whenever the bags on \(A(Q)\) have
size at most \(u-r\), for nonempty \(Q\).

\textbf{Composition lemma.} Every bag subset in \(G\) has price at most

\[                     H+1000K+2m(r-1).\]

Here is the saving to look for. The term \(2m(r-1)\) pays for narrow cuts
across the whole line. The allowance \(1000K\) pays for a constant number
of nearby blockers, however many cuts there are. If we had to remember
all \(m\) blockers on the way down, this estimate would fail.

We first decide where to split the line. This plan is common to all requests.
Only after making it do we follow the ancestors of one request. This distinction
keeps us from storing every separator.

\textbf{How far can a request reach?} Zone \(i\) consists of \(B_i\) and
the gap immediately before it. Zone \(m+1\) is the trailing gap. At most
\(5K\) vertices of \(S\) meet any zone. Charge the same and adjacent bands
directly. A vertex from any farther band must itself span the intervening
neighbor band, so belongs to that neighbor\textquotesingle s blocker.

An \emph{anchor} is any common position of a request. If \(Q\) above has
anchor in zone \(j\), all the intervals of \(A(Q)\) lie in zones \(j-1\)
through \(j+1\), since a path to the anchor cannot span an intervening
band.

\textbf{Plan all sparse cuts first.} Fix a topological order of \(G\).
Call a nonempty local request hard if the maximum bag size on \(A(Q)\)
exceeds \(u-r\).

Start with the zone range \([1,m+1]\). For a range \([a,b]\), stop if \(b-a<25\)
or there is no hard request anchored in zones \(a+10\) through \(b-10\).
Otherwise among these hard requests choose \(Q\) with earliest last member
in the order. Let \(j\) be its anchor zone. Use the two guards \(B_{j-2},B_{j+2}\).
Put

\[              T=(S_{j-2}\cup S_{j+2})\cap
                         \operatorname{Anc}_G(Q).\]

Every member of \(T\) precedes the last member of \(Q\), as \(Q\) avoids \(S\).

The choice of \(Q\) has two jobs. Its crowding will make the next cut small.
Its early position will let us compute \(T\) without another hard request
in the interior.

In \(G-T\) there are fewer than \(r\) disjoint paths spanning the segment
from the beginning of the first guard to the end of the second. For each
such path take a subpath running between those outer endpoint positions
in one direction. It avoids \(A(Q)\).

Otherwise the prefix through its first visit to \(A(Q)\) spans the starting
guard, as \(A(Q)\) lies in zones \(j-1\) through \(j+1\). The prefix hits
the guard\textquotesingle s blocker and leads to \(Q\), so hits \(T\).
Thus \(r\) disjoint paths would occupy \(r\) places outside \(A(Q)\) at
every position it uses, contradicting hardness.

By the two directed cuts, reserve at most \(2(r-1)\) vertices of \(G-T\)
to block this span. Recurse on \([a,j+2]\) and \([j-2,b]\). The eligible
split zones of the children are disjoint subsets of those of the parent,
excluding \(j\), so there are at most \(m\) splits. The whole plan uses
the original \(G\). Apply the separator rule once to the union of the reserved
cuts, for at most \(2m(r-1)\) places. It remains to handle any one bag
request after their deletion.

\textbf{What if the interior is easy?} Work in any induced subgraph with
all intervals in \([a,b]\). Assume no local bag request among its vertices
outside \(S\) anchored in zones \(a+10\) through \(b-10\) is hard. Here
local prices are still measured in the original \(G-S\). Restrictions can
only lower the cost, by projecting the schedule to the required ancestors.

Then every request in this subgraph costs at most \(H+125K\). For \(b-a<25\)
simply reserve all remaining \(S\) by the separator rule. Otherwise reserve
the blockers at \(a+10,a+11,b-11,b-10\). Each resulting request anchored
at or before zone \(a+10\) has all its ancestors in the first twelve zones,
since no path to it spans \(B_{a+11}\). Pay at most \(60K\) for all \(S\)
there and \(H\) for local requests.

The last twelve zones work symmetrically for anchors at or after \(b-10\).
For any other anchor the outer guards \(B_{a+10},B_{b-10}\) confine the
ancestors to zones \(a+10\) through \(b-10\). Reserve all remaining \(S\)
at cost at most \(mK\). Every local request now costs at most \(H-mK\).

\textbf{Follow one request.} Keep only its ancestors in the remaining graph.
At each node they have all intervals in its range. Keep earlier computed
external parents available. A leaf is settled by the preceding bound.

At a split first compute just the members of \(T\) still in this ancestor
graph, in topological order, retaining them. For each member restrict to
its ancestors. All their vertices precede the last member of \(Q\), so
by the choice of \(Q\) the preceding bound applies, with at most \(2K\)
extra places for other members. Treat these computed vertices as deleted
and restrict to ancestors again. The planned span is now blocked.

\textbf{When can we forget a guard?} For an anchor in zone \(i\le j-3\)
continue with the left child. No remaining ancestor reaches zone \(j+3\),
since that would span both guards. For \(i\ge j+3\) continue with the right
child. Discard earlier held values whose intervals miss the chosen range.

An external parent still needed must meet it, by edge overlap, and any
held target contains the anchor. All earlier \(T\) vertices still held
meet one of the first or last five zones of the current range. Indeed each
touched a guard within four zones of the endpoint introduced at that split,
and the range only shrinks. This costs at most \(50K\) places total by
the bound per zone.

\textbf{What if the request itself lies between the guards?} For an anchor
in zones \(j-2\) through \(j+2\), compute and retain the needed members
of \(S_{j-3}\cup S_{j+3}\) in topological order. Each such vertex is anchored
on the corresponding band, so its request can descend into that child.
It has index distance five from the new endpoint. Since future split zones
stay at least ten zones from both ends, this request always follows just
that side.

Thus the exception can occur only once on a branch. Even freezing all existing
reservations for these calls costs at most \(54K\) places. With these two
blockers held, the central request\textquotesingle s remaining ancestors
lie in zones \(j-3\) through \(j+3\). Reserve all \(S\) there and finish
locally for at most \(H+35K\).

\textbf{Count the calls.} Apart from the global reserved cuts, a call using
the bound \(H+125K\) or the central finish has at most \(110K\) other places
occupied, allowing both a frozen and a running set of earlier values. Each
descent has at most \(m\) splits with at most \(2K\) such calls per split
to acquire \(T\), and one finish. The single central exception adds at
most \(2K\) descents without an exception. All placements occur in these
calls. Thus one plus the number of placements before applying the global
separator rule is at most

\[        (2K+1)^2(m+1)2^{\lambda(H+125K)}
                  \le 2^{\lambda(H+133K)}.\]

This proves the stated bound with room to spare.

\section{Depth accounting}\label{depth-accounting}

A play may be arbitrarily longer than the longest path. Cutting its time
axis in half would therefore give the wrong bound. Instead we mark endpoints
of a few paths that cover the current segment. There are few endpoints
because each path is short.

A smaller piece either inherits fewer endpoints or acquires a denser cover.
Eventually many covering intervals cross the whole piece. Those vertices
are no longer in the subproblem, yet they occupied memory there. This is
the permanent saving that lets us start again at smaller width.

Put

\[ t=\max(2,\lfloor(\log(2D))^{1/3}\rfloor),\qquad
 L=\lceil\log_t(100tD)\rceil .\]

Then \(L\ge t^2\) and \(L=O(\log(2D)/\log\log(4D))\). Use the same parameters
throughout. Take \(\lambda=\log(2t)\), so that \(m+1\le2^{4\lambda}\) whenever
\(m\le8t\).

Fix an ambient graph of width at most \(w\). The current graph is an induced
subgraph with full intervals in a segment and width at most \(u\le w\).
A cover consists of distinct \textbf{ambient} vertices covering each position
of the segment at least \(k\) times. At stage \(j\), \(0\le j\le L\), at
most \(40tkD/t^j\) of their endpoints lie in the segment, counted with
multiplicity.

Here \(w\) remembers the width before deletion and \(u\) measures what
is left. We give each half the weight so that a saving in either one helps.
The last term rewards a denser cover or fewer remaining endpoints. Our
price bound for a bag subset is

\[        F(w,u,k,j)=CL(w+u)/2-Ak(L+j),
        \qquad A=10^5,\quad C=100A .\]

For a nonempty request start with \(u=w,k=1,j=0\).

Restrict to its ancestors and the span of their intervals. A path from
a vertex attaining the leftmost endpoint to a requested vertex covers the
way to the common position. Do the same from the right. At most \(2D\)
vertices give the initial cover. Since \(\lambda L=O(\log(2D))\) and removals
never outnumber placements, the claim gives both bounds.

\textbf{Spend the cover.} Induct first on \(w\), then in decreasing order
of \(k\le w\), then in decreasing order of \(j\). Empty requests are free.
If at most \(k/2\) endpoints remain, choose \(k\) witnesses at any position.
At least \(k/2\) of them have no endpoint in the segment and so span it.
None can be current, since every current interval lies wholly inside the
segment.

Restart on the current graph as fresh ambient graph of width

\[     w'=\min(u,w-\lceil k/2\rceil)\le (w+u)/2-k/4.\]

Even \(CLw'\) fits the budget. This also handles \(j=L\).

\textbf{Cut by endpoint count.} Otherwise, place pivots at endpoint ranks
\(\lceil iE/t\rceil\), \(1\le i<t\), where \(E\) is the current endpoint
count. Use distinct pivot singletons and the intervening and exterior nonempty
gaps as separate tiles. Every gap has at most \(E/t\) endpoints, even for
ties. There are fewer than \(2t\) tiles.

In each tile peel off a shortest thin prefix, and repeat once on the remainder.
Then peel up to two shortest thin suffixes from what remains, stopping
in either direction if none exists. Here thick means admitting \(2k\) disjoint
spanning paths in the current graph.

Take the peeled bands as cuts. Each has a blocker of size at most \(K=6k\).
Use the two directed cuts of total size below \(4k\) and include the entire
bag at the last position of the prefix (first of the suffix) if it has
size below \(2k\). There are \(m\le8t\) bands. Set \(r=\lceil k/t\rceil\).

Consider any local request after these deletions. Its ancestor intervals
have connected union since they lead to one common position. Restrict to
these ancestors and this union.

\begin{itemize}

\item
  If the union lies in one gap tile, retain the cover and advance to \(j+1\).
\item
  Otherwise get a new \(2k\)-fold cover at stage zero. Indeed each peeled band consists of a thick or empty part and one position. If that position has fewer than \(2k\) vertices it is now empty. Otherwise take exactly \(2k\) witnesses there. An unpeeled middle is thick or empty unless two bands were peeled at both ends. In that exceptional case no local request reaching outside the tile can meet the middle. A path to the common position would span one of the two intervening bands, even if the common position lies between them. A pivot tile has no such middle. At most nine pieces per tile suffice. Use the covering paths or singleton witnesses from \textbf{before} deletion. The union has at most \(18t(2k)D\) vertices, hence at most \(40t(2k)D\) endpoints. This case necessarily has \(2k\le w\).
\end{itemize}

\textbf{Pay for composition.} Advancing one stage saves \(Ak\). Doubling
\(k\) and resetting the stage saves \(Ak(L-j)\), also at least \(Ak\).
When local width is at most \(u-r\), use this smaller current width in
the same transition. This saves an additional \(CLr/2\ge mK\) without changing
the ambient graph.

Apply composition with \(H=F-Ak\ge mK\) since \(k\le w\) and \(L\ge t^2\).
Its overhead is at most \(6000k+16k<Ak\). This closes the induction. Previously
deleted witnesses and newly missing paths have not been counted twice.
A restart uses the larger of two width savings, which is at least half
their sum.

\subsection{Sharpness with two independent parameters}\label{sharpness-with-two-independent-parameters}

Let \(s,d\ge2\). Among single-sink graphs of depth at most \(d\) admitting
a play of space at most \(s\) with guesses the largest black price is

\[                    \Theta(s\min\{s,f(d)\}).\]

Allow arbitrary indegree. For the other upper bound use the classical quadratic
simulation (Nordstr{\"o}m, Theorems 12.1 and 12.4~\cite{Survey}).

Take \(K(q,q)\) from Theorem 12.5 there, with \(O((q+1)^{q+1})\) vertices,
black price at least \(q^2\) and a two-color play in \(3q+1\) places. Choose
\(q\) a small constant times \(\min\{s,f(d)\}\) rounded down. For large
minimum the size fits in \(d-1\) and \(3q+1\le s/2\). Replace each vertex
by \(b=\lfloor s/(3q+1)\rfloor\) independent copies and each arc by all
corresponding arcs. Join the sink copies to one new sink. Play on entire
groups one pebble at a time, then finish with \(b+1\) places.

Conversely project any black play up to the final placement by declaring
a vertex present exactly when all its copies are held. Each completion
needs every parent copy. Hence the cost is at least \(bq^2\). For bounded
minimum use a star with \(s-1\) inputs.

Without copying, \(K(q,q)\) with \(q\) of order \(f(d)\) already shows
the largest ratio is \(\Theta(f(d))\) under either a depth or a vertex
bound \(d\), even at indegree three.

In fact this ratio survives three restrictions together.
Use the \hyperref[the-cost-of-the-separation]{one-pass construction}
below with \(M\) the least power of two at least \(q\) and \(q=\lfloor c f(d)\rfloor\).
Its order is \(\exp(O(q\log(2q)))\le d\) for small absolute \(c\)
and large \(d\). It has indegree at most two and total degree at
most three. With one placement per vertex the two colors need
only \(O(q)\) places, while even unrestricted black play needs
\(\Omega(q^2)\). One-pass black play matches that order. Thus
recomputation on either side is unnecessary for the extremal
ratio. Here the two-color allowance grows with \(d\).

\subsection{How much depth must survive deletion?}\label{how-much-depth-must-survive-deletion}

Delete any \(e\) original vertices, leaving depth at most \(d\ge1\). Then
\(B\le e+O(s f(d))\). Compute the deleted vertices in topological order
and retain them. For each choose a lifetime in the given play, using its
bag of parents outside the deleted set as the request in the interval lemma.
Delete \textbf{all} copies of the chosen \(e\) labels from the lifetime
graph. Each outside ancestor computation can only need already held deleted
parents.

Finally request the sink if necessary. The first placement of a deleted
label never takes more than its reserved place. Thus even deleting half
the black price in vertices must leave a path of length \(s^{\Omega(s)}\)
in a quadratic separation.

\subsection{When implications have several possible proofs}\label{when-implications-have-several-possible-proofs}

The interval lemma also applies when there is no fixed graph to pebble.
Write a Horn clause as a rule \(A\to y\) or a denial \(A\to\bot\), where
\(A\) is a set of variables, possibly empty. Use distinct variables within
a clause and discard tautologies. The dependency graph has arcs \(x\to y\)
for \(x\in A\) in positive rules. A head may have many alternative rules.

\textbf{Corollary.} Suppose a refutation uses at most \(s\) distinct variables
on the board at once. It starts empty, downloads clauses and may add any
Boolean consequence of the board or erase a line. All input premises require
explicit downloads.

Suppose deleting a set \(Z\) from the dependency graph leaves an acyclic
graph of depth at most \(D\ge1\). Then monomial calculus has a refutation
in variable space and degree at most

\[                         |Z|+O(s f(D)).\]

Only the downloaded rules need be counted in the graph. Any field works.
This estimate does not charge for length. We give a separate size simulation
under a download budget below.

\textbf{Proof.} Give each uninterrupted lifetime of a board variable its
own name. The renamed downloads are inconsistent. Otherwise a model of
them makes every board true by induction, since each inference coexists
with the premises it needs.

Starting from no facts, fire the renamed rules whenever their premises
are known. Some denial is violated, or the final set of fired names is
a model. Keep the rule first establishing each name.

These rules form a DAG ordered by firing, even if the original system has
cycles. At each chosen rule the participating lifetimes share the download
position. So do the premises of the violated denial.

For each label from \(Z\) ever fired, compute its \textbf{first} fired
copy, in that order, and retain the label. To do this apply the interval
lemma to its nondeleted premises and their ancestors in the firing DAG
with all \(Z\) copies removed. These premises are a bag subset. Every deleted
parent needed here has its label already available, because it fired earlier.

The remaining depth is at most \(D\) by projection. Pay for the new label
inside the \(|Z|\) reservation. Clear temporary facts. Finally use the
same procedure for the denial.

In projecting to original variables keep one copy per label while any is
needed. At an actual placement some original rule has all its premises
held.

To convert this black schedule to monomial calculus, work backwards from
the denial. Write \(m_U=\prod_{x\in U} x\). The denial supplies \(m_A=0\).
Multiply by missing held variables to start with the monomial of the final
set.

Undo an erasure by multiplication. Undo a placement of \(y\) into \(U\)
using its rule \(A\to y\), by adding \(m_{U\setminus A}\) times the axiom
\(m_A(1-y)=0\) to \(m_{U\cup\{y\}}=0\). This gives \(m_U=0\) and ends eventually
at \(1=0\). Only monomials and multiples of axioms were multiplied. The
live variables and degrees fit the same bound, even during the multiplications.
An empty denial is immediate.

For ordinary single-sink pebbling formulas with explicit downloads, the
ratio of MC to PC \textbf{variable} space is \(O(f(D))\). Take \(Z=\varnothing\)
in the corollary. This also avoids a convention issue in applying Jaser
and Tor{\'a}n, Observations 4.1 and 4.3~\cite{JT}. If an inference can use
input premises for free, the one-vertex inputs \(x\) and \(1-x\) already
yield \(1\) with no variable on the board. The argument above allows competing
rules and charges one place per deleted label regardless of its number
of copies. It does not bound the ratio logarithmically on unrestricted
cyclic systems or compare the number of monomials on the two boards.

\section{The cost of the separation}\label{the-cost-of-the-separation}

We first build the examples for the lower bounds. They are deliberately
wasteful in one respect. Every recursive call gets fresh vertices. A later
argument shows that reuse cannot beat their order of separation under a
placement budget. Replacing that budget by a vertex bound on arbitrary
plays would require a new argument.

\textbf{One-pass construction.} Let \(M\) be a power of two, \(p=4095M\)
and \(2\le q\le M\) an integer. There are single-sink graphs of indegree
and outdegree at most two and total degree at most three with

\[  N=\Theta(p\log p\, q^q),\qquad W=\Theta(p),\qquad B=\Theta(pq).\]

All constants are absolute. The two upper bounds admit exactly one placement
on each vertex.

For fixed \(\varepsilon>0\), take \(q=\lfloor(\varepsilon/2)\log p/\log\log p\rfloor\)
for large \(p\). Then \(q^q=p^{\varepsilon/2+o(1)}\), giving a saving of
order \(\log W/\log\log W\) on \(O_\varepsilon(W^{1+\varepsilon})\) vertices.

Another regime has \(N=p\log^{O(1)}p\) and an unbounded separation of order
\(\log\log p/\log\log\log p\), by taking \(q\) of this order. The general
black upper bound \(O(N/\log N)\) already requires \(N=\Omega(pq\log(pq))\)
for these prices (Nordstr{\"o}m, Theorem 6.1~\cite{Survey}).

\subsection{What was known}\label{what-was-known}

Wilber\textquotesingle s theorem~\cite{Wilber} gives the first ratio above
with indegree two. The published comparison, Lemma 1.5~\cite{Relative}
states polynomial size. We make no claim about the size of Wilber\textquotesingle
s own graph beyond that comparison.

There is a direct comparison with the Kalyanasundaram-Schnitger construction
as given in Nordstr{\"o}m, Definitions 12.13-12.15~\cite{Survey}. Each block
there includes a mesh of \(p(p+1)^3\) vertices. With \(k=p/q\) integral
and \(q\) levels, the displayed construction has size \(\Theta(p^4(q+1)^q)\)
by summing over the blocks. Our proof keeps the idea of guessing a vertex
before using old data but replaces the large meshes and the argument for
their space cost.

Setting \(q=M\) gives \(B=\Theta(W^2)\) only at \(\exp(\Theta(p\log p))\)
vertices, the same order in the exponent as the known quadratic examples.
The \hyperref[depth-accounting]{depth bound} shows this order is necessary,
excluding polynomial size in Open Problem 8~\cite{Survey}.

\subsection{The interval we need}\label{the-interval-we-need}

An input or output is \emph{visited} if it carries a pebble at some configuration
in the stated interval, including its endpoints. Counts of visited vertices
always count distinct vertices. Restricting a play to a subgraph and ignoring
edges from outside gives a legal play, possibly with idle steps and an
arbitrary initial configuration.

Use the Gilbert-Tarjan graph \(X_M\) of Nordstr{\"o}m, Definition 7.2 and Lemma
7.4~\cite{Survey} with \(p=4095M\). A superconcentrator connects any equally
sized input and output sets by vertex-disjoint paths, without a prescribed
pairing. Use the linear-size indegree-two networks of Corollary 5.17 there.

Start with one at \(M=1\). For \(M=2m\) split the inputs in half. Feed
each corresponding pair into a common source of a half-width network. Follow
it in series by two copies of \(X_m\) and a second half-width network,
with matching edges between successive components. Each final value feeds
corresponding positions in both output halves.

Add direct edges from every input to the corresponding output. In particular
there are \(p\) disjoint paths from inputs to outputs. Use distinct ports
and retain only vertices leading to outputs.

The size is \(\Theta(p\log p)\). A black sweep takes \(O(p)\) space, retaining
the input row, executing each half-width component in turn, and keeping
each output row until it feeds the next component. The recursion adds \(O(p)\)
positions to one call of half width and the linear-size components fit
in \(O(p)\) positions.

\textbf{Interval lemma (Gilbert and Tarjan).} In a play with either or
both colors on \(X_M\), suppose each endpoint has at most \(3M\) pebbles
and at least \(80M\) outputs are visited. There is a subinterval with at
least \(M\) pebbles throughout and at least \(180M\) inputs visited.

For a black play the lemma needs only the initial bound. Append free erasures,
then truncate the witness interval at the original end. Every visit during
erasures already occurs at that end. If the witness lies entirely in the
erasures take the original end alone.

\subsection{How to use an input twice}\label{how-to-use-an-input-twice}

We need to keep an old row available across a recursive call. Instead of
copying it, guess the state just before the old row is read. The call will
supply what is needed to check the guess. We use one such state for a whole
group of entries. This grouping is what keeps the cost of a stack of guesses
small.

All modules have \(p\) inputs and \(p\) outputs with \(p\) disjoint paths
between them. Feeding a module adds one edge per input from the corresponding
preceding output. The input vertices are sources before feeding. Set \(G_0=X_M\).
For \(\ell\ge1\), start \(G_\ell\) with a copy of \(G_{\ell-1}\). Append
\(q-1\) units in sequence. Each unit does the following.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}

\item
  Feed the current row \(U\) to a fresh copy of \(G_{\ell-1}\), called the child, obtaining outputs \(V\).
\item
  Partition the indices into groups of size at most \(q\), using \(\lceil p/q\rceil\) groups. For each group make a path with one new vertex per read. Read first all the group\textquotesingle s \(V\) values and then all its \(U\) values. A read has the value read and the preceding path vertex, if any, as parents. Denote the last \(V\) read by \(C\) and the last \(U\) read by \(R\).
\item
  Add a fresh \(X_M\). Its input at index \(i\) has parents \(V_i\) and the \(R\) of its group. Its outputs are the next current row.
\end{enumerate}

The first copy\textquotesingle s inputs and the last row are the module\textquotesingle
s terminals. The disjoint paths persist through the edges from \(V\) to
the new inputs. Finish \(G_q\) by a path reading all its outputs, with
the final read as the single sink. Every vertex leads to this sink.

There are \(q\) recursive copies per level plus \(q-1\) fresh graphs \(X_M\)
and \(O(pq)\) other vertices. More precisely if \(x=|X_M|\), one unit beyond
its child adds \(x+2p\) vertices. Hence \(|G_\ell|=q^\ell x+(q^\ell-1)(x+2p)\),
before the final \(p\) reads.

\textbf{Try one group.} If its two indices are 1 and 2, the path reads

\[                  V_1,\quad V_2,\quad U_1,\quad U_2.\]

We have \(U\) now. The child will return \(V\) later. Guessing the vertex
after the second read lets us perform the last two reads immediately. We
need to keep only the guess and the final answer.

With white pebbles, guess \(C\) in every group and perform just the \(U\)
reads, keeping each \(R\). Run the child, consuming \(U\) and returning
\(V\). Perform the \(V\) reads up to the predecessor of \(C\) and discharge
\(C\) with its parents present. In a singleton group just use the one \(V\)
parent.

Now sweep \(X_M\) using \(V\) and the retained \(R\) values. A call first
transfers its external inputs to its own source row, releasing the external
row when allowed. During recursion the extra storage per level is at most
\(2\lceil p/q\rceil\) for \(C,R\) pairs.

All transfers, path sweeps and nonrecursive work use \(O(p)\) places in
total at the active level. Thus peak is \(O(p)\).

For black alone keep \(U\) during the child and read each path in forward
order after it returns, for \(O(pq)\) peak. Both schedules place each vertex
just once and clean up after use.

The last \(X_M\) forces \(W\ge M\) by the interval lemma. Its outputs must
all be visited since their descendants on the final path must be checked,
and this subgraph starts and ends empty.

\subsection{The last expensive computation of the prefix}\label{the-last-expensive-computation-of-the-prefix}

A black player could throw the old row away and compute it again. To include
that strategy, look at the \emph{last} time the old computation was expensive.
We will force a later one. The proof needs only visits to many outputs,
since a player could consume them one by one.

\textbf{Invariant.} Starting with at most \(M\) arbitrary black pebbles,
visiting at least \(80M\) outputs of \(G_\ell\) costs peak at least \(H_\ell=M+\ell(q-1)M/q\).
More precisely the prefix ending after \(j\) appended units costs at least
\(H_{\ell-1}+jM/q\), for \(0\le j\le q-1\). No simultaneous output requirement
is imposed.

Induct first on \(\ell\), then on \(j\). The interval lemma handles \(G_0\),
and \(j=0\) is the preceding level. Write \(P\) for the preceding prefix,
\(h=H_{\ell-1}+(j-1)M/q\) for its bound and assume peak strictly below
\(h+M/q\). Call a time high if there are at least \(h\) pebbles on \(P\).

The last unit\textquotesingle s \(X_M\) has an interval \(I\) with at least
\(M\) pebbles there throughout and at least \(180M\) input visits. There
can be no high time in \(I\). But by the end of \(I\) there must have been
a high time. Indeed the \(180M\) visited inputs have disjoint paths from
\(U\) through the child. At most \(M\) of the paths were blocked at the
initial configuration. Every other path forces its \(U\) vertex to be visited.
Apply the invariant for \(P\).

\textbf{What could have been saved?} Let \(a\) be the last high time through
the end of \(I\). At \(a\) the entire last unit has fewer than \(M/q\)
pebbles. Discard groups with a pebble on their read path or on any of their
\(X_M\) inputs at \(a\). This discards fewer than \(M\) indices.

The remaining visited inputs in \(I\) belong to groups covering at least
\(179M\) indices in all. Each such group needs a complete read path after
\(a\), since the path and the demanded input were empty then. This is why
a single saved read can cost at most \(q\) indices.

\textbf{Why must the old row be needed again?} Stop at the first time \(80M\)
distinct \(V\) values have been visited since \(a\), counting those present
at \(a\). Such a time exists by the required reads. By that cut, the child
invariant gives a time \(t\) with at least \(H_{\ell-1}\) pebbles in the
child. In particular \(t>a\), since \(H_{\ell-1}\ge M\).

The retained groups whose \(C\) was reached after \(a\) and by the cut
cover at most \(80M\) indices. All \(V\) values in each such group were
visited and the groups are disjoint. Thus groups covering at least \(99M\)
indices still have all their \(U\) reads ahead of them.

At \(t\) fewer than \(h+M/q-H_{\ell-1}=jM/q\le M\) pebbles lie outside
the child. The play on \(P\) from \(t\) to the end of \(I\) starts with
at most \(M\) and visits at least \(99M\) outputs. This forces another
high time, contradicting the choice of \(a\). The invariant follows. Applying
it to \(G_q\) gives \(B\ge qM\) even with arbitrary recomputation.

\subsection{Bounding the degrees}\label{bounding-the-degrees}

In each constituent linear-size superconcentrator of \(X_M\), give each
branching vertex a separate binary distribution tree with one incoming
edge. Extend input and output ports by one edge. The total degree is now
at most three, each input has one outgoing edge and each output has one
incoming edge. Disjoint paths used different vertices, so routing survives.
The size stays linear since the sum of indegrees was linear.

Inside \(X_M\) these port choices suffice. The first superconcentrator\textquotesingle
s inputs receive two edges and send one. The last one\textquotesingle s
outputs receive one and send two. Each inner copy receives one edge per
input and sends one per output. At the remaining interfaces make the following
changes after building the graph.

\begin{itemize}

\item
  Give every row value \(U_i\) or \(V_i\) with two uses a unary copy feeding both uses.
\item
  At each new \(X_M\) input with two external parents put the two incoming edges on a fresh vertex feeding that input.
\item
  For each \(R\) feed its group through a path of unary copies, one per use, each serving its own use and the next copy if any.
\end{itemize}

These changes add only linear size. A black play projects back without
increased space. Group all unary copies with their original producer, and
each new two-parent vertex with its following input. Represent a group
by one pebble whenever occupied. The first placement in an empty group
must be on its first vertex and requires the original parents. Thus the
black lower bound still holds.

The last \(X_M\) remains intact for the two-color lower bound. For the
upper bounds transfer row values to their copies as produced. Supply the
new inputs in group order by walking each distribution path just once after
the child returns. This costs \(O(p)\) space at the active level and leaves
the number of pebbles retained during recursion unchanged.

\subsection{Depth and memory with two inputs}\label{depth-and-memory-with-two-inputs}

The same example can have depth \(O(p q^q)\). Thus for depth at most \(D\)
and two-color allowance \(s\), the largest black price at indegree two
and total degree three is at least

\[             \Omega(\min\{D,s^2,s f(1+D/s)\}).\]

The upper bound is \(O(\min\{D,s^2,s f(D)\})\): in addition to the earlier
bounds, depth-first evaluation keeps only a bounded number of results per
level. The orders agree for \(D=O(s)\) and for \(D\ge s^{1+\varepsilon}\)
with fixed \(\varepsilon>0\). The gap is when \(D/s\) grows but is subpolynomial
in \(s\).

\textbf{Making the networks shallow.} The interval lemma allows any linear-size
superconcentrators of the stated widths and indegree. Here is an existence
argument to make the depth bound explicit. For width \(v>4095\) use a network
of half the width recursively. Connect the inputs directly to the outputs
so every two subsets of size at least \(v/4\) have an edge between them.
Also connect the inputs to the half-width inputs so every set of at most
\(v/4\) inputs can be matched into them. Use the reverse construction on
the output side. Greedily match designated inputs to designated outputs
by direct edges until at most \(v/4\) remain per side. Route the rest through
the recursive network.

For the direct edges take 32 random neighbors per input, independently
with replacement. Failure has probability at most \(4^v(3/4)^{8v}<1\).
For a matching layer do the same with half as many destinations. The probability
that some \(j\) inputs, \(j\le v/4\), have fewer than \(j\) neighbors is
at most

\[ \binom vj\binom{v/2}j(2j/v)^{32j}
 \le (2e^2\,2^{-30})^j.\]

The sum is below one. Choose good layers separately and use complete connections
at the fixed base width. Keep only vertices on paths from external inputs
to external outputs. This removes unused internal ports without losing
any routing. Balanced binary merges and distribution trees preserve disjoint
routings, cost linear size in total and add \(O(\log v)\) depth per level.
The network depth is therefore \(O(\log^2 v)\).

The depth of \(X_{2m}\) is at most twice that of \(X_m\) plus \(O(\log^2(2m))\),
hence \(O(m)\) by summing the geometric series with quadratic weights.
Each unit adds \(O(p)\) depth beyond its child, including its distribution
paths since \(q\le M\). Summing over the recursion and final reads gives
\(O(p q^q)\).

For bounded \(D/s\) a single \(X_M\) with a path reading its outputs suffices:
choose \(p\) a small multiple of \(\min(D,s)\) up to rounding. Otherwise
take \(p\) a small multiple of \(s\) and \(q\) a small multiple of \(\min(s,f(1+D/s))\),
rounded down. The constants can ensure \(q\le M\) and \(q^q\le D/s\) for
large parameters. Bounded target prices need only one vertex.

\section{Cut where the computation is cheap}\label{cut-where-the-computation-is-cheap}

Index time by placements only. Use the configuration immediately after
each placement. Each lifetime still starts somewhere. Just before a white
removal its parents coexist with that pebble at the last preceding placement
since intervening removals only delete. The interval proof therefore applies.
A segment of \(n\) positions can wholly contain at most \(n\) lifetimes.

\textbf{Profile lemma.} Suppose every induced problem with all intervals
inside a segment of length at most \(M\) can answer a bag request in space
\(P\). In a segment of length \(n\ge M\) suppose at most \(M\) positions
have occupancy greater than \(K\), for integers \(M,K\ge1\). Then any such
request costs at most

\[                         P+O(K f(n/M)).\]

Throughout one can restrict requests to at most two vertices if the indegree
is at most two. Every new request in composition is a subset, a singleton
or a parent set.

A cut through the middle could be the one expensive position. Move the
cut in \textbf{both} directions until it becomes cheap. The piece trapped
in between is short.

Mark positions of occupancy at most \(K\). Measure width only at marked
positions in the composition lemma, including when testing hardness. Its
one use of width is at a position witnessing hardness, and the bypassing
paths cover that position as well. Requests can still be anchored anywhere.
Use space alone, equivalently a large enough time denominator for the finite
schedules involved.

Fix an integer \(t\ge2\). In any current segment of length at most \(Mt^j\),
with marked width at most \(u\le K\), the bound is

\[                 P+2000u(t^2+j).\]

At \(j=0\) use the hypothesis. At \(u=0\) each nonempty request and its
ancestors have connected interval union avoiding every mark, so again use
the hypothesis.

For current length \(a>M\) put pivots at \(\lceil ia/t\rceil\) for \(1\le i<t\).
Select the nearest mark weakly to either side of each pivot when available.
Use distinct selected positions as singleton bands blocked by their full
bags. In any remaining gap containing a pivot there is no mark. Such a
gap has length at most \(M\). All other gaps have length at most \(a/t\),
including the two ends. The ancestors of any local request lie in a single
gap.

Apply induction at \(j-1\). In composition use blocker bound \(u\), \(m\le2t\)
and \(r=\lceil u/t\rceil\). The inductive bound is at least \(mu\) and
losing \(r\) places saves at least \(2000rt^2\ge mu\). The overhead is
at most \(1000u+2m(r-1)\le1004u\). This closes the induction. Take \(t=\max(2,\lfloor(\log(2n/M))^{1/3}\rfloor)\)
and \(j=\lceil\log_t(n/M)\rceil\). Then \(t^2+j=O(f(n/M))\).

\subsection{Which memory budgets bind?}\label{which-memory-budgets-bind}

Let \(s\) be a positive integer space allowance. For a play let \(a_i\)
denote occupancy at placement \(i\) and put \(N_h=\#\{i:a_i\ge h\}\). For
\textbf{any real} \(\alpha\ge0\) compare

\[       W_\alpha=\max_{h\ge1}h^\alpha N_h,\qquad
       A_\alpha=\sum_i a_i^\alpha .\]

Thresholds are positive integers. At zero both count placements.

At one the sum measures total memory over placements. The maximum tests
just one threshold at a time. Always \(W_\alpha\le A_\alpha\), but at one
a list with \(N_h\) of order \(m/h\) up to \(\sqrt m\) and zero afterwards
can lose a logarithm in the reverse direction.

\textbf{Theorem (simultaneous budgets, absolute constants).} Impose a nonempty,
possibly infinite family of bounds \(W_p\le H_p\), \(p\ge0\), \(1\le H_p<\infty\),
on \textbf{one play} of peak at most \(s\). Use \(L(x)=\log(2x)\) for indegree
at most two and \(L(x)=1\) for unrestricted degree.

First find the largest integer \(b\) between \(1\) and \(s\) that fits
every budget at once. The test is

\[                  b^{p+1}L(b)\le H_p\quad\text{for every }p.\]

Such an integer exists since \(1\) passes every test. Next measure how
much room the most restrictive budget leaves at scale \(b/2\). A placement
of weight \((b/2)^p\) would use that much of \(H_p\). In units of \(bL(b)\)
such placements the allowance is

\[                X=\inf_p\frac{2^p H_p}{b^{p+1}L(b)} .\]

The largest possible black price is

\[                     \Theta\big(b\min\{b,f(X)\}\big).\]

The answer has the same order even requiring a \textbf{single placement
per vertex} and the stronger joint bound

\[                   \sum_i\sup_p\frac{a_i^p}{H_p}\le1.\]

In particular we can require every sum bound simultaneously. The bounded
degree examples also have total degree at most three. At unrestricted degree
one can additionally require depth at most \(d\ge2\) by inserting \(f(d)\)
into the minimum.

Two numbers suffice. The highest affordable base scale \(b\) might be fixed
by a peak or high power. The surplus \(X\) measures how long one can run
at half that scale, in units of \(bL(b)\). A different budget can limit
this duration. For example, with \(W_0\le T\) and \(W_1\le A\), the surplus
is the smaller of \(T/(bL(b))\) and \(2A/(b^2L(b))\). The stronger bound
may charge time on some steps and memory on the others.

With just \(\alpha=0\) and budget \(T\), the base scale at bounded degree
is of order \(\min(s,T/\log(2T))\). The surplus factor is \(T/(b\log(2b))\).
With just \(\alpha=1\) and budget \(A\), without a binding space cap, the
maximum black price is of order \(\sqrt{A/\log(2A)}\) at indegree two,
and \(\sqrt A\) at unrestricted degree. Even a bound on \(hN_h\) alone
forces these upper bounds.

Counting all moves instead changes the sum at one by at most a factor of
two. Pair each downward crossing with a distinct earlier upward crossing
at the same level.

\textbf{Upper bound.} At length at most \(M=\lceil4bL(b)\rceil\) pay \(O(b)\).
For unrestricted degree retain everything. At indegree two use the general
\(O(M/\log(2M))\) black bound on the ancestors of each individual target,
retaining the first result while computing the second. A whole bag here
could be too large. This is why we limited the request size.

At most \(M\) positions have occupancy above \(2b\). Indeed if \(b<s\)
then some \(p\) has \(H_p<(b+1)^{p+1}L(b+1)\). Divide by \((2b)^p\) to
bound the count. Otherwise there are none. Apply the profile lemma at \(K=2b\)
to grow the available length to \(M_0=\lceil M X\rceil\) for \(O(b f(X))\)
additional space.

Pick an exponent \(\alpha\) with \(2^\alpha H_\alpha/(b^{\alpha+1}L(b))\le 2X\),
which needs no attained infimum. In particular \(2^\alpha\le 2X\). For
\(i=0,1,\ldots\) put

\[        M_i=\lceil M X\,2^{(\alpha+1)i}\rceil,\qquad
        K_i=\lfloor b/2^i\rfloor .\]

At most \(H_\alpha(2^i/b)^\alpha\le M_i\) positions exceed \(K_i\). For
\(K_i>0\) use the lemma to grow from \(M_i\) to \(M_{i+1}\) at cost \(O(K_i f(2^{\alpha+2}))\).
At zero the whole play fits.

Summing gives \(O(b f(X))\). Here \(f\) is increasing up to absolute factors
and \(f(x^c)=O_c(f(x))\) for fixed \(c\ge1\).

For the quadratic cap, if \(b=s\) apply the usual simulation. If \(b<s\)
return to the exponent \(p\) failing at \(b+1\). When \(p\le b\), \(X<2^{2p+2}\)
so already \(f(X)=O(b)\). Otherwise even a single placement at the peak
costs its \(p\)-th power, so the peak is at most \((b+1)((b+1)L(b+1))^{1/p}=O(b)\).
At unrestricted degree the peak \(h\) is always \(O(b)\) since reaching
it forces at least \(h/2\) placements at occupancy at least \(h/2\). This
also gives the asserted depth cap.

\textbf{Lower bound.} Write \(v\) for the minimum in the answer. For sufficiently
large \(b\) and bounded \(v\), use the one-pass construction at \(q=2\)
with \(M\) a small constant times \(b\) up to dyadic rounding, or a star
of that scale at unrestricted degree. Bounded \(b\) needs just one vertex.

For large \(v\) take \(q=\lfloor c v\rfloor\). At bounded degree choose
\(M\) a power of two between \(\eta b/2\) and \(\eta b\), with \(c<\eta/2\).
At unrestricted degree start with \(M\) between \(q\) and \(2q\), then
take \(\lfloor\eta b/q\rfloor\) copies per vertex and join the sink copies
as in the depth proof. The uncopied size \(\exp(O(q\log(2q)))\) fits in
\(d-1\) for sufficiently small \(c\) when depth is specified.

In either case the black price is \(\Omega(\eta bq)\), the one-pass peak
is at most \(C\eta b\), and the placement count is at most

\[                 C\eta b L(b)\exp(C q\log(2q))\]

for an absolute \(C\). Choose \(\eta\) so \(C\eta\le1/2\), then \(c\) small
enough that the exponential is at most \(X\) for large \(v\), using \(f(X)\log(2f(X))=O(\log(2X))\).
Now every placement costs at most

\[             \sup_p (b/2)^p/H_p=1/(bL(b)X).\]

Thus even the sum of the pointwise largest charges fits.

This explains the \(2^p\) in \(X\). Ignoring a constant in the peak before
raising it to a variable power could change the answer.

\section{How much repetition does a black simulation need?}\label{how-much-repetition-does-a-black-simulation-need}

Count placements. The number of moves is between this count and twice this
count in a play starting empty. The input budget is one successful black-white
play with at most \(s\) pebbles and \(T\) placements. We bound the length
of a black play on the same graph, without charging for finding either
play. Logs are binary.

\textbf{Simulation theorem.} Let \(2\le s\le T\), \(X=T/s\). Give the black
player space \(S\), writing \(y=S/s\). For \(y\ge C\min\{s,f(X)\}\) with
a sufficiently large absolute \(C\), the worst minimum number \(\tau\)
of black placements satisfies

\[ \log(2\tau)=\Theta\left(\log(2T)+
              \frac{\log(2s)\log(2X)}{\log(2y)}\right).\]

One graph on \(T\) vertices attains the lower bound simultaneously for
all such \(S\). It has a one-pass play with guesses in \(s\) places. For
\(T\ge s^3\) it can have total degree at most three. Its two prices satisfy

\[        W=\Theta(s),\qquad B=\Theta(s\min\{s,f(X)\}).\]

The quantifier on the upper bound is stronger. It covers every play meeting
the two budgets, even one revisiting vertices.

At \(s=\lfloor T^{1/3}\rfloor\) the logarithm is of order \(\log^2 T/\log(2\min\{y,X\})\).
Above \(y=X\) we can store every vertex and the time stays at \(T\). Thus
even a polylogarithmic increase over the guessing budget \(s\) can leave
a superpolynomial time cost. Any fixed positive power of \(T\) as the factor
makes polynomial time sufficient. The bound prices the simulation on the
whole class. For a graph with a smaller actual space minimum it need not
describe time at that minimum.

\subsection{Counting the calls in the space simulation}\label{counting-the-calls-in-the-space-simulation}

Put \(g=\min\{s,f(X)\}\). We first give a single schedule using \(O(sg)\)
places and \(2^{O(\log(2T)+g\log(2s))}\) placements. The point of the minimum
is that the proof must still be fast when the supplied play is extremely
long.

Number the interval starts one at a time, breaking ties arbitrarily. End
each interval at the last start no later than its old end. This preserves
every old bag as a subset of some new bag, and each new bag lies in an
old bag. Now there are at most \(T\) positions and at most one vertex starts
per position.

\textbf{Two ways to get a smaller call.} Fix an integer \(t\ge2\) and put
\(h=\lceil s/t\rceil\). Work inside an open integer interval \((l,r)\)
with at most \(s t^j\) positions and width at most \(u\le s\). Only vertices
entirely inside it are in the problem. To answer any one bag request we
claim space \(O(s(1+p))\) and at most

\[          (1+s)\big(C_1 t(s+1)^3\big)^p
          \qquad\text{for}\quad p=j+\lceil u/h\rceil\]

for one plus the number of placements. Width zero is trivial. At \(j=0\)
there are at most \(s\) vertices, so topological order suffices.

Put \(B=s t^{j-1}\). We want either a short interval of at most \(B\) positions
or a width drop of \(h\). To see how to get both options, imagine inserting
vertices in topological order and watching the bags fill.

\textbf{Plan the cuts before doing any work.} At positions from \(l+B\)
through \(r-B\) look for a bag with at least \(k=\max(1,u-h+1)\) occupants.
Choose as pivot the position whose \(k\)th occupant comes earliest in a
fixed topological order. Mark all later occupants there, fewer than \(h\).
Plan recursively on the two open sides using only intervals wholly inside
each side, with the same \(B,u,k\). Stop a branch when there is no pivot.
Distinct pivots are at least \(B\) apart. Thus there are at most \(t+1\)
pivots. All marked vertices together cost at most \((t+1)(h-1)\le2s\).
Use the separator rule on this one set. Each resulting request uses the
same plan, even when restricted to fewer vertices.

\textbf{Follow the requested position.} In the remaining graph keep the
two boundary bags of the current range. They start empty. Every still relevant
interval meeting the range without lying inside meets one of its boundaries.
At a pivot acquire its remaining occupants in topological order.

How do we acquire one such vertex? Its unheld parents form a bag request
in the strict earlier prefix. In that prefix every interior position from
\(l+B\) through \(r-B\) has width at most \(k-1\), by the choice of the
earliest \(k\)th occupant. Cut at these two positions using the separator
rule. The end gaps are short and the middle has width at most \(\max(0,u-h)\).
If the cuts would cross, use just a midpoint, leaving two short gaps. Each
resulting call lowers \(p\). At a leaf with no pivot apply the same cuts
to the whole remaining request, since the width bound now holds without
taking a prefix.

Once the pivot is held, continue only on the side containing the requested
position, finishing immediately on equality. Retain the pivot as the new
boundary and discard the displaced boundary values that do not reach it.
A held target reaching into the new range cannot be lost this way. Restrict
each acquisition to the needed ancestors after deleting held vertices.
Any missing parent outside the current range meets a boundary by the shared
bag property and is already held. This also explains why the plan remains
valid after restrictions: deleting vertices only shrinks the earlier prefixes.

\textbf{Cost.} The marks, two boundaries, current pivot and two cuts use
\(O(s)\) places in addition to a single smaller call. The outer separator
gives at most \(2s+1\) requests. Each follows at most \(t+1\) pivots with
at most \(s\) acquisitions apiece and one finish. Each pair of cuts contributes
at most \(2s+1\) smaller calls. Counting the separator placements themselves
by multiplying one plus the cost gives the claimed recurrence.

If \(f(X)\le s\), take \(t=\max(2,\lfloor\sqrt{\log(2X)}\rfloor)\). Then
\(j=\lceil\log_t X\rceil\) satisfies \(j+t=O(f(X))\). If \(f(X)>s\), take
\(t=\max(2,\lceil X^{1/s}\rceil)\) instead. Now \(p\le2s\) and \(s\log(2s)=O(\log(2X))\).
This proves the schedule bound. In fact for any fixed \(\epsilon>0\) take
\(t=\max(2,\lceil X^{1/a}\rceil)\) with \(a=\lceil s/\epsilon\rceil\).
Then \(p\le a+s\) gives space \(O_\epsilon(s^2)\) and at most \(T^{1+\epsilon}2^{O_\epsilon(s\log(2s))}\)
placements.

For every integer \(a\ge2\) there is also a simulation in \(s(1+(a-1)\lceil\log_a X\rceil)\)
places with at most

\[       (1+s)(1+(a-1)s)^{\lceil\log_a X\rceil}-1\]

placements. Use the same quantile cuts with \(a\) parts and reserve all
their bags together at each level. The whole ancestor set of each resulting
request fits in one gap.

\section{A tree of repeated requests}\label{a-tree-of-repeated-requests}

Return to the requests \(A,B,A,B\). Think of a row as the output of a child.
Four requests become \(N\), and each round now asks for \(R\) children
in turn. The expensive object is a whole row. The cheap object is the state
just before we begin to read it.

Fix integers \(R\ge2\), \(N\) a positive multiple of \(R\) and \(k\ge0\).
There are single-sink graphs of the following two types.

\begin{itemize}

\item
  With unrestricted degree the size is \(\Theta(NR^k)\).
\item
  With indegree and outdegree at most two and total degree at most three the size is \(\Theta(N^2 R^k)\).
\end{itemize}

In either case one placement per vertex suffices with both colors in \(4(k+1)N\)
places. Every black play using at most \(RN/64\) places takes at least
\((3N/4)^{k+1}\) placements. In both versions black alone can also finish
in \(4(k+1)N\) places, so for \(R\ge256(k+1)\) this is a time obstruction
even on graphs with a cheap black space bound.

Use a full \(R\)-ary tree with \(k\) edges on a root-to-leaf path. At each
node make \(N\) outputs \(y_i\), \(1\le i\le N\). Each is a unary copy
of a private vertex \(z_i\). To compute \(z_i\) require all earlier outputs
\(y_j\), \(j<i\), of this node, and at a nonleaf all \(N\) outputs of child
\(1+((i-1)\bmod R)\) as well.

Thus in each consecutive block of \(R\) indices we ask once for every child.
The root\textquotesingle s \(y_N\) is the unique sink. Edges run up the
tree or forward in the local order. Every child is used. The number of
tree nodes is between \(R^k\) and \(2R^k\).

To reduce the degrees replace the test at \(z_i\) by a private path ending
at \(z_i\), with one vertex per read. Each step needs the value read and
the preceding step if any. Read the local earlier outputs first, then the
required child outputs, each list in increasing index order. For an empty
list of all reads use a single source.

To distribute \(y_j\) use a unary path starting at \(y_j\), one vertex
per use. Each such vertex serves one read and feeds the next path vertex
if any. For no uses keep just \(y_j\). Serve local uses before uses by
the parent. Within either list serve tests in increasing index order at
the consumer.

All edges between different paths retain the required direction. A read
has at most two incoming edges and one outgoing edge. A distributor has
one incoming edge and at most two outgoing edges. The \(\binom N2\) local
reads at each node and at most \(N^2\) additional reads there give the
stated size, since each read also accounts for at most one distributor
vertex.

\textbf{One pass with guesses.} At unrestricted degree guess every \(z_i\)
of this node and put a black pebble on every \(y_i\). At a leaf discharge
the guesses in index order. Else process children one at a time in child
order. When a child returns its output row, discharge all guesses assigned
to it in increasing index order and release that row. Return this node\textquotesingle
s own row.

For the version with binary tests, at a nonleaf guess \(b_i\) for each
\(i>1\), the last local read of test \(i\). When a child returns, process
the child part of each assigned test in increasing test order, starting
from \(b_i\) if \(i>1\). Obtain \(z_i\) and then \(y_i\), retaining the
outputs. Once all children are done, walk the local parts in increasing
test order to discharge the \(b_i\) guesses, using the earlier outputs.
Leaves compute directly in increasing order.

Each row pebble walks its distribution path according to the prescribed
uses. A returned row has one pebble at the next use of each value with
uses left. It need not be at the very first copy. Clear a value after its
last use, except the root sink.

One active node needs at most \(2N\) own values, a returned row of at most
\(N\) and two transient places for a read or a path transfer. Since \(N\ge2\),
this fits \(4N\) per level. No vertex is placed twice.

\textbf{Black feasibility.} Compute local outputs in increasing order,
retaining the first copy of each. For each output compute the required
child\textquotesingle s whole row afresh, use it and clear it. In the binary
version one can always walk a distribution path again from its retained
first vertex to any desired use, discarding temporary copies.

At an active node the two rows and at most three transient places for a
read and path transfer fit \(4N\). At a suspended node only the previously
computed outputs need stay. This argument places no time limit on the feasible
black play.

\textbf{Why black replay is forced.} For a subtree of height \(h\) allow
an arbitrary initial configuration with at most \(N/8\) pebbles there.
Mark an index at its top node if any vertex of its private test or its
output distribution path is initially occupied. For unrestricted degree
these are just \(z_i,y_i\). There are at most \(N/8\) marks. Suppose every
unmarked output \(y_i\) is visited during the interval. We claim at least
\((3N/4)^{h+1}\) placements inside the subtree under the stated black space
cap.

For each unmarked index take its first completion, the first placement
of \(z_i\). Such a placement is required since its output was absent. These
completions occur in index order among unmarked indices. Indeed each private
test starts empty and must read every earlier output, and an initially
empty distribution path can only be reached from its own \(y_j\).

In particular \textbf{all child reads for the first completion occur after
all earlier unmarked completions}, using the reads on the dependency path
of that completion. For a private path trace back from its final placement
to the specific preceding placements supporting it. A failed earlier attempt
at the test cannot change this order. For an unrestricted test use the
parent configuration just before placement.

\textbf{Charge a round once.} At height zero there are at least \(7N/8\)
completions. At positive height divide time into \(N/R\) blocks, ending
each at the last unmarked completion among indices through that block of
\(R\), or at the original start if none has occurred. Count moves after
the previous endpoint up to and including the new endpoint.

At each block start at most \(R/8\) children can hold more than \(N/8\)
pebbles each, since peak is at most \(RN/64\). Of all \(N\) requests at
least

\[                 N-N/8-(N/R)(R/8)=3N/4\]

are therefore unmarked and start their block with at most \(N/8\) pebbles
in the requested child.

For each such request mark indices afresh in that child using this block
start. Every child output whose index is unmarked must be visited in the
block, since its distribution path was empty and the parent reads every
child output in that block. Apply induction to the child.

There are two reasons we may add the bills. Inside a block the requests
go to different children, so they charge disjoint vertices. Across blocks
they charge disjoint times. Thus the induction gives

\[              (3N/4)\,(3N/4)^h=(3N/4)^{h+1}.\]

From an empty root the sink forces visits to all its earlier outputs, giving the result.

\subsection{One graph for every simulator budget}\label{one-graph-for-every-simulator-budget}

\textbf{Upper bound.} When \(f(X)>s\), the first schedule already has logarithmic
cost \(O(\log(2T))\). Otherwise if \(y\le\log^3(2X)\) use the first schedule.
Then \(\log(2y)=O(\log\log(4X))\) and its space fits by the hypothesis
on \(C\). If \(y\ge X\), simply retain all vertices. In the remaining case
take \(a=\lfloor\sqrt y\rfloor\). Since \(\log(2X)<y^{1/3}\), the space
fits for sufficiently large \(C\). Taking logarithms of the second schedule
gives the claimed bound. Both schedules work for any bag request in a lifetime
graph of width \(s\) on at most \(T\) vertices.

\textbf{Lower bound.} A tree tuned to a particular space budget could be
easy at twice that budget. Instead include a tree for each power of two
in the useful range. Each can be very small because only the logarithm
of time has to be matched. The order of the components is fixed before
the simulator chooses its space.

Use all dyadic \(z\) with

\[              C f(X)\le z\le\min(s^{1/20},X^{1/200}).\]

For each such \(z\), set

\[ k=\left\lfloor\frac{\log X}{100\log z}\right\rfloor,\quad
 R=\lceil 4000(k+1)z\rceil,\quad
 N=R\left\lfloor\frac{s}{20(k+1)R}\right\rfloor .\]

Here \(k\ge2\) and \(k+1\le z\) for large \(C\), by the lower limit on
\(z\). Consequently \(R\le z^3\), \(R^k\le X^{3/100}\) and \(N\ge s/(40(k+1))\).
Indeed \(z\le s^{1/20}\) makes the unrounded multiple at least two. Thus
\(RN/64\ge sz\), and one tree forces at least \((3N/4)^{k+1}\) placements
for \(S\le sz\). Its logarithm is \(\Omega(\log(2s)\log X/\log z)\).

When \(f(X)>s\), \(y\ge Cs\) makes the second term at most a constant times
the first. Otherwise, if the least power of two at least \(y\) belongs
to the grid, use its tree. Otherwise \(2y>\min(s^{1/20},X^{1/200})\) and
the second term in the claimed logarithm is already \(O(\log(2T))\). Every
vertex of the final graph must be visited, giving this first term unconditionally.

With no degree restriction the trees use \(O(sX^{3/100}\log(2X))\) vertices
in all. Reducing the total degree to three raises the bound to \(O(s^2X^{3/100}\log(2X))\).
These are \(o(T)\) for growing \(X\) in their respective ranges, since
the latter assumes \(s\le\sqrt X\). The tree grid can be empty. It costs
at most \(s/5\) places with guesses at any one time.

To force the price as well, add the lower example from the placement theorem
at space \(\lfloor s/4\rfloor\) and placement budget \(\lfloor T/4\rfloor\).
At bounded degree the surplus factor has \(f\) of order \(f(X)\) since
\(X\ge s^2\). This component has a one-pass play and forces the desired
black price. Its guessing price is \(\Omega(s)\) at bounded degree by the
last network \(X_M\). At unrestricted degree include a separate star on
\(\lfloor s/4\rfloor\) vertices to guarantee this.

Join the component sinks by a running conjunction. Start with a fresh source.
After each component place a vertex with parents the running value and
the new sink, then erase both. Pad with a unary path to exactly \(T\) vertices.
There is room for all these vertices for sufficiently large \(s,X\) and
for the single extra running value.

Every black play restricts to plays visiting each component sink. The placement
theorem supplies the matching price upper bound.

For bounded \(s\) a path suffices. For bounded \(X\) at unrestricted degree
take a star on \(s\) vertices and pad its sink with a path. In the bounded
degree range bounded \(X\) already bounds \(s\). This completes the uniform
estimate.

\subsection{Earlier time bounds}\label{earlier-time-bounds}

Nordstr{\"o}m, Section 1.1, p. 16:7~\cite{Relative} notes the time blow-up
of the particular quadratic-space simulation of Meyer auf der Heide. The
lower bound here is against \textbf{every} black schedule in its stated
space range. At a sufficiently large constant times the square, our upper
bound gives polynomial time for every supplied play.

The bit-reversal comparison in Lemma 1.3 there~\cite{Relative} and Alwen,
de Rezende, Nordstr{\"o}m and Vinyals, Theorems 9 and 10~\cite{AdRNV} gives
different time bounds for the two games. For each fixed number of layers
the displayed trade-offs differ by a factor of order the space at the same
budget in their common range. The tree above permits a one-pass play with
guesses and forces repeated visits even when the black player gets extra
space.

The cited comparisons do not establish priority. In particular the degree-size
examples in Jaser and Tor{\'a}n, Section 3.2~\cite{JT} transfer black time
lower bounds. The comparison here also requires \textbf{shorter proofs
in a different system at smaller space on the same formulas}, and a converse
for the whole class.

\section{The cost of eliminating guesses in algebraic proofs}\label{the-cost-of-eliminating-guesses-in-algebraic-proofs}

This gives a proof-system consequence with the same logarithmic curve.
Use explicit downloads as above. Allow arbitrary sound Boolean consequences,
which includes polynomial calculus (PC) on Boolean assignments. Start with
any refutation of a Horn CNF with at most \(T\) input downloads and at
most \(s\) variables present simultaneously. Assume \(2\le s\le T\). Let
\(X=T/s\), \(S\ge C s\min\{s,f(X)\}\) and \(y=S/s\).

\textbf{Theorem.} Over any field there is a monomial calculus (MC) refutation
using at most \(S\) variables and degree at most \(S\), of size at most

\[         2^{O(\log(2T)+\log(2s)\log(2X)/\log(2y))}.\]

For \(T\ge s^3\) the exponent is best possible up to constants for large
\(s\). One Horn formula for each pair of budgets suffices for all \(S\)
in this range. Its clauses have width at most three and each variable occurs
at most three times.

It has a linear-length resolution refutation of width at most three and
a linear-size PC refutation, each in variable space \(s\). The PC proof
has degree at most three and at most two monomials per line. Beyond MC
it suffices to multiply equations \(1-x\) and \(u(1-x)\) by variables,
with \(u,x\) variables.

The MC lower bound needs only the \textbf{degree} limit. It holds even
if we charge just once for each different set of variables in a monomial,
ignoring both powers and repetitions.

For the systems see Jaser and Tor{\'a}n, Definitions 2.6-2.9~\cite{JT}. Size
counts expanded monomials with repetition. In PC one may take linear combinations
and multiply by variables. In MC one may multiply only a monomial or a
monomial times an axiom. A positive rule \(U\to x\) is \(m_U(1-x)=0\) and
a denial is \(m_U=0\). The goal is \(1=0\).

\textbf{Upper bound.} In the firing argument above keep only the ancestors
of the violated denial\textquotesingle s premises. Each fired name has
a different establishing download. There are at most \(T\) vertices, with
intervals in download order, shortened to the span of the events using
that name. The premise request is a single bag subset. The two time simulations
apply in this graph, regardless of cycles or choices of rule on the original
labels.

Project by holding a label while any copy is held. On introducing a label
use the rule of its arriving copy. The reverse monomial calculation given
above costs \(O(s'+1)\) monomials for each move and for initialization,
where \(s'\le T\) is the actual simulated space. Multiplication adds no
new variable outside the two configurations of the move. This polynomial
overhead fits the exponent.

\textbf{Lower bound.} Take the ordinary pebbling formula of the bounded
degree graph just constructed, including the denial of its sink. Use the
construction with a sufficiently small constant fraction of \(T\) for the
graph order and of \(s\) for its guessing space, so the final denial and
the running value fit. These changes preserve the claimed order. Every
variable occurs once as a head and at most twice as a premise, counting
the denial.

\textbf{Read a play off the monomials.} For pebbling formulas, Jaser and
Tor{\'a}n, Lemma 3.4 and Theorem 3.6~\cite{JT} use a graph on monomials to
bound time by size plus degree. We need only the sets of variables that
actually appear. This also works for Horn formulas with cycles and alternative
rules.

Draw a vertex for the support of each monomial in the expanded proof. The
constant \(1\) gives the empty set. Between these vertices allow two moves.
Erase one variable, or add \(x\) when the current set contains the premises
of a rule for \(x\).

\textbf{Claim.} From the empty set we can reach a set containing the premises
of a denial.

Suppose otherwise. Give each monomial value one if its support is reachable
and zero otherwise. Extend by linearity. This is a test on polynomials,
not an assignment to their variables. Compare the zero propagation criterion
of Berkholz and Grohe, Lemma 2.3~\cite{BG}. Here we need the test only
on monomials present in this proof.

\begin{itemize}

\item
  Every multiple of a rule by a monomial passes the test with value zero. Its two supports coincide or are joined both ways by a placement and an erasure. The same holds for a Boolean axiom since powers do not change supports.
\item
  A monomial multiple of a denial has value zero by assumption.
\item
  Linear combinations preserve zero. So does multiplying a derived monomial of value zero by a variable. If its enlarged support were reachable, erasing that variable, when new, would reach the old support.
\end{itemize}

These are all MC steps. The final constant has value one, a contradiction.
Conversely, inside any family of supports closed under taking subsets,
such a path suffices. The backwards proof above uses only subsets of its
successive configurations.

Take a simple path. With \(N\) distinct supports it has at most \(N-1\)
moves to the first sink visit. Its space is at most the degree. Clearing
all other pebbles adds no placement. The black placement bound therefore
applies directly to \(N-1\) at every allowed budget.

\textbf{Why resolution can finish quickly.} Return once more to \(A,B,A,B\).
Suppose we have \(A\) but the state needed to begin the second \(A\) request
is still missing. A proof can record the implication from this missing
state to the answer. Later, when \(B\) supplies the state, one resolution
gives the answer. We need a special property of these examples. A line
never has to remember a whole stack of guesses. A recursive call starts
with units and returns units.

In a binary replay tree let a child return its row as unit clauses. With
these units walk the child part of each assigned test to derive \(b_i\to y_i\),
or the unit \(y_1\) for the first test. Indeed, given \(b_i\to u\) and
a rule \(u,v\to w\) with \(v\) a known unit, resolve away \(v\) first and
then \(u\). The result is \(b_i\to w\).

Keep the last implication for each test. When all children are done, visit
tests in increasing index order. Earlier outputs are now units, so the
local reads derive the unit \(b_i\), yielding \(y_i\). Advance distributor
units in the prescribed order and erase their predecessors. At a leaf use
units directly.

In the component forcing the space separation, use units for \(U\) to walk
the second half of each read path, deriving \(C\to R\) by the same two
resolutions per step. Keep these implications across the child call. The
child uses only units for its inputs. The returned \(V\) units give \(C\),
hence \(R\).

All networks and unary transfers use forward unit propagation. At most
one extra premise per suspended read path survives, as in the one-pass
space accounting. The conjunction and padding finally give the sink unit.
Resolve it with the denial.

Each vertex costs constantly many width-three lines. Erase temporary clauses
immediately. The live variable count is at most a constant times the corresponding
one-pass allowance, so the fixed fraction chosen above suffices. Each input
is read only once.

\textbf{How little extra multiplication suffices?} Every pivot above resolves
\(a\to x\) with \(b,x\to z\), where \(a,b\) are single variables or the
constant one, and \textbf{at least one is one}. Indeed we remove a known
unit first from every two-premise rule. Only then do we substitute a conditional
answer. Write \(z=0\) in the final denial. The equations are \(a(1-x)\)
and \(bx(1-z)\), both set to zero.

First form \(P=ab(1-x)\) and \(Q=abx(1-z)\). A multiplication to get \(P\)
is needed only if \(a=1\), and one to get \(Q\) only if \(b=1\). Thus it
suffices to permit multiplication of units and single-premise implications.
Now add \textbf{before} subtracting:

\[ \begin{aligned}
 P+Q &= ab(1-x)+abx(1-z)\\
     &= ab-abxz.
 \end{aligned}\]

The two copies of \(abx\) have cancelled. To remove the remaining dependence
on \(x\), use the same first line once more:

\[ \begin{aligned}
 (P+Q)-zP &= (ab-abxz)-(abz-abxz)\\
          &= ab(1-z).
 \end{aligned}\]

Even \(zP\) requires multiplying only a unit or a single-premise implication.
Omit it at the denial. Every intermediate line therefore has at most two
monomials and degree at most three. The construction works over every field
with constant cost per pivot and no other variables. The distinction is
which derived equations may be multiplied, even when all lines stay this
short.

\section{When the degree limit disappears}\label{when-the-degree-limit-disappears}

The last separation leaves a loophole. Could MC simply use larger monomials?
Give each true fact several possible witnesses. A proof must work with
every choice. It need not use the same computation for different choices.

\textbf{Unrestricted separation.} There are minimally unsatisfiable formulas
on \(n\) variables with clause width at most three and at most three occurrences
per variable. They have linear-length width-three resolution proofs and
linear-size PC proofs of degree at most four. Yet over every field, even
with no degree or space cap, the least number of distinct monomial supports
in an MC proof is

\[                         2^{\Theta(n/\log n)} .\]

The least MC size has the same order in the exponent. Minimality means
that deleting any one clause restores satisfiability.

\textbf{How a choice of witnesses prices memory.} Replace every variable
of an unsatisfiable Horn formula by the OR of \(r\ge2\) fresh bits. A selection
on a set \(U\) picks one bit per variable. Write \(m_u\) for their product.
For a rule \(A\to x\) or a denial on \(A\), take one input per selection
\(a\) on \(A\):

\[             m_a\prod_{j=1}^r(1-x_j)=0
             \qquad\text{or}\qquad m_a=0,\]

respectively. A source gives the disjunction of its bits.

Walk from the empty set until a denial\textquotesingle s premises are all
present. Erase one fact or add one justified fact at a time. For degree
budget \(d\) allow a placement from \(U\) only if \(|U|+r\le d\). Give
the walk cost

\[ C=\sum_{\text{states }U}r^{|U|}
       +(2^r-r-1)\sum_{\text{placements from }U}r^{|U|}.\]

Count both endpoints and all visits. The first term pays for one witness
per fact. The second pays for reading a whole disjunction when adding a
fact. Two possible witnesses already make the first charge exponential
in memory.

\textbf{Weighted walk theorem.} Let \(C_d\) be the minimum cost, infinite
if there is no walk. Let \(H_d\) and \(L_d\) minimize distinct supports
and expanded size respectively in degree at most \(d\). Then

\[             C_d\le H_d\le O(C_d),\qquad
             H_d\le L_d\le O(r C_d).\]

The constants are absolute. Unless a denial is empty, minimum degree is
exactly the smallest peak of a walk plus \(r-1\). Indeed, every nonzero
peak is attained by a placement. An empty denial has degree zero.

\textbf{Lower bound.} Independently keep one uniform bit of each block,
setting the rest to zero. Use only supports occurring in the proof that
survive, viewed as sets of original variables. Allow an erasure between
two such sets differing by deletion of one variable. Allow a placement
only when witnessed by an actual monomial multiple of a rule in the proof,
including the rule itself.

Consider such a multiple with base monomial \(Qm_a\). If the base dies,
the entire line dies. Otherwise only the base and its product with the
kept bit of \(x\) survive. If \(x\) already occurs in the base, their supports
agree. Otherwise they witness the placement from the base support \(U\).
All premises are present and the original term containing all \(r\) head
bits had degree at least \(|U|+r\).

Apply the linear test directly to the original proof. Give a monomial value
one exactly if it survives and its projected support is reachable. Rule
multiples evaluate to zero by the preceding paragraph. Boolean multiples
have equal supports. Multiplying a zero-valued monomial preserves zero
because survival of the product implies survival of the factor and any
new bit can be erased. Thus some surviving denial multiple must be reachable.
Otherwise the final \(1\) would have value zero. Take a simple witnessing
path for each outcome.

A fixed support with one bit in each of \(k\) blocks can appear on this
path only if all \(k\) choices match, with probability \(r^{-k}\). It pays
\(r^k\) at most once. Its expected charge is at most one.

Each witnessed placement also supplies \(2^r-r-1\) proof supports extending
the selected base by at least two head bits. These do not survive, but
the original rule multiple contained them. Each identifies its head as
the unique block with multiple bits and fixes every base choice. It can
be charged \(r^{|U|}\) at most once, with probability at most \(r^{-|U|}\).
Summing both kinds of charges bounds expected walk cost by the number of
distinct supports. Every outcome costs at least \(C_d\).

\textbf{Upper bound.} Follow a cheapest walk backwards. At each \(U\) derive
\(m_u=0\) for every selection. Start with the denial, multiplying in the
missing bits one at a time. Undo an erasure by multiplying each known monomial
by each choice of the lost bit.

To undo a placement of \(x\) we have \(m_u x_j=0\) for every \(j\). At
two bits one more multiplication gives \(m_u x_1x_2=0\). The rule with
the remaining context supplied is

\[          m_u-m_u x_1-m_u x_2+m_u x_1x_2=0.\]

Cancel the last three terms and keep \(m_u=0\). In general generate each
nonempty subset product once from a smaller one. Add the signed terms in
a balanced binary tree before subtracting their sum from the rule multiple.
Each of \(r\) levels costs at most \(2^r\) occurrences and adds no new
support.

We also need the rule multiples. Start with the premises and extend selections
in a fixed order on \(U\). Keep each prefix for all its continuations.
There are at most \(\sum_{i=0}^{|U|}r^i\le2r^{|U|}\) prefixes, each costing
\(2^r\) terms. Use the same prefix count at the denial. No line exceeds
degree \(d\). Since \(2^r-r-1\ge2^r/4\) for \(r\ge2\), the walk pays for
all of this within the stated factors. We impose no memory limit on the
proof.

\textbf{How large can the cost be?} For fixed \(r\) and fixed Horn width
at least three the worst exponent is of order \(n/\log n\) on \(n\) original
variables. For the upper bound keep one establishing rule per first firing
leading to a violated denial. Add a sink requiring its premises. This gives
a bounded-indegree DAG on \(N\le n+1\) vertices. Use Lengauer and Tarjan
as stated in Nordstr{\"o}m, Theorem 6.2~\cite{Survey}. For large \(N\) take
\(s=\lceil K N/\log N\rceil\) with \(K\) a sufficiently large constant.
This exceeds the required lower threshold and the visiting time is at most

\[                 s\,2^{2^{O(N/s)}}\le s\,2^{\sqrt N}.\]

Stop just before placing the sink. The weight per step is at most a constant
times \(r^s\). This gives size \(2^{O(n/\log n)}\). Bounded \(N\) costs
only a constant.

For the lower bound take \(q=2\) in the one-pass construction, using its
pebbling formula. With \(N\) vertices its black price is \(B=\Theta(N/\log N)\).
Every walk pays at least \(r^B\) even without a degree cap. A single pass
in space \(O(B)\) matches the exponent. We next keep the separation while
limiting both clause width and occurrences.

\subsection{Three literals and three occurrences}\label{three-literals-and-three-occurrences}

Set \(r=2\). A two-parent rule \(a,b\to x\) now has clauses of width four.
We need three. Think of the first parent\textquotesingle s chosen bit \(a_i\)
as a ticket. After checking the second parent we stamp the ticket, without
recording which bit of that parent supplied the evidence.

Concretely introduce a private variable \(t_i\) per gate and first bit
choice. Use the clauses

\[       \neg a_i\lor\neg b_j\lor t_i \quad (i,j=1,2),
       \qquad
       \neg t_i\lor x_1\lor x_2\quad(i=1,2).\]

Sharing \(t_i\) across the two choices of \(j\) matters. Given \(b_1\lor b_2\),
two resolutions give \(\neg a_i\lor t_i\) in width three. Next obtain \(\neg a_i\lor x_1\lor x_2\).
Use \(a_1\lor a_2\) to get \(x_1\lor x_2\). A unary gate needs only the
latter pair of implications. Proceed in topological order, starting with
the source pairs and ending with the two negative sink units.

\textbf{Can a stamp conceal too much?} Again keep one independent uniform
bit per block and set the others to zero. If bit \(j_*\) of the second
parent is kept, substitute

\[                         t_i\ \longmapsto\ a_i b_{j_*}\]

before zeroing the other bits. Each proof monomial maps to zero or a single
monomial. Let \(h\) be the largest surviving projected support size under
this choice.

We claim \(h\ge B\). Give a surviving monomial value one just when its
projected support is reachable in the original black game with \(h\) places.
All other monomials have value zero. Here we allow every configuration
of size at most \(h\). A multiplication by a stamp can add two labels.
If the product has value one, erase the new labels one at a time to recover
the old support.

A first clause at the gate either vanishes or gives \(a_i b_{j_*}(1-a_i b_{j_*})\).
Its terms have the same support, even after multiplication. A second clause
vanishes or gives a legal gate rule on the selected bits. Source and unary
clauses behave as before. All Boolean multiples have equal supports. If
\(h<B\), every sink denial multiple also evaluates to zero, contradicting
the final constant. This argues on the original proof without assuming
substitution preserves MC inferences.

For a fixed proof support, count the distinct blocks specified by explicit
bits or by the first bits of stamps. If there are \(k\), survival has probability
at most \(2^{-k}\). Each specified block is first parent at at most two
gates. Hence the image contains at most \(3k\) labels, including second
parents. Every selection therefore needs a support with \(k\ge B/3\). A
union bound requires at least \(2^{B/3}\) distinct supports.

\textbf{Limit occurrences.} Every variable so far occurs constantly often
and with both signs. Make a copy per occurrence, positives first, then
negatives. Link consecutive copies \(p,q\) by \(\neg p\lor q\). Each copy
now occurs at most three times. Identify copies to see that the preceding
lower bound still holds. Each new implication gives two terms of equal
support. The number \(n\) of variables is \(\Theta(N)\).

Take the last positive copy as representative. By resolution along the
links move positive literals forward and negative ones backward to their
representatives. This takes constant work per clause without increasing
width. Thus the width-three proof still has linear length. For PC, multiply
each pivot premise by the missing falsity factors of the resolvent and
add. The pivot factors sum to one. Multiplication by \(1-z\) uses subtraction
after multiplication by \(z\). At most the three resolvent variables and
the pivot occur, each to power at most one, so degree four and constant
size per resolution suffice.

\textbf{Why no clause is redundant.} Before making copies, omit one gate
clause. Set its head and descendants false and all other vertices true
with just one selected bit. Choose the parent bits specified by the missing
clause. At a failed binary gate leave both stamps false for a missing first
clause. For a missing second clause set just its stamp true and choose
its first parent bit. At every other gate stamp exactly the tickets with
both required parents present. This also handles a missing source or unary
clause. For a missing sink denial choose its bit as the only true sink
bit, with all vertices true.

Constant copies preserve these witnesses. If a link is missing, make its
prefix true and suffix false. For a cut before the last positive copy,
start from the witness for the first positive occurrence. Its variable
was false and the change only improves positive literals. For a cut at
or after the last positive copy use the last negative occurrence instead.
Its variable was true and only negative literals improve. This proves minimality.

\section{A ceiling for every resolution proof}\label{a-ceiling-for-every-resolution-proof}

The matching upper bound needs no knowledge of the stamps or copies. Start
with \textbf{any} resolution refutation. Its lines can be wide and each
conclusion can be used many times.

\textbf{Theorem.} Charge one plus the width of each resolution line, including
inputs used. Let \(L\) be the total and \(d=L/\log(2+L)\). Over every field
there is an MC refutation of degree \(O(d)\) and size \(2^{O(d)}\), simultaneously.
The same upper bounds hold for a Nullstellensatz identity written as a
sum of monomial multiples of input and Boolean equations. Both orders are
best possible for MC. Indeed the sparse examples above also require degree
\(\Omega(d)\), since each variable projects to at most two labels and \(h\ge B\).

Keep a product saying that every line currently in memory is true. We want
to go from the empty product to zero. Adding a consequence leaves the product
unchanged on Boolean inputs. Deleting it is safe for the same reason \textbf{if
its premises are still present}. This is the rule of reversible pebbling.

\textbf{The price of reversibility.} Give each vertex positive integer
weight \(w_v\). Charge each placement or erasure at \(v\) the fixed cost

\[ c_v=w_v+\sum_{u\to v}w_u,\qquad m=\sum_v c_v,\qquad b=\max_v c_v.\]

Both moves require all parents. For \(S\ge C m/\log(2+m/b)\) we can visit
every vertex and return to empty in weight at most \(S\) and total cost
at most

\[                 S\,2^{2^{O(1+m/S)}} .\]

Compare the ordinary pebbling bound in Nordstr{\"o}m, Theorem 6.2~\cite{Survey}.
We must pay for cleaning up. Fetching each parent separately can lose the
time saving we need.

\textbf{Cut the graph.} Freeze the original move costs. In an induced subgraph
\(H\) give ourselves a second charge for internal edges:

\[ M=\sum_{v\in H}c_v+\sum_{u\to v\text{ in }H}w_u.\]

Initially \(M\le2m\). With local budget \(S\) write \(z=M/S\). If \(z\le1\),
visit everything in topological order and reverse at cost at most \(2S\).
Otherwise maintain \(S\ge1024 b\,4^{16z}\). This holds initially for large
enough \(C\) since \(z\le2\log(2+m/b)/C\) and \(S/b\ge C(m/b)/\log(2+m/b)\).

Split a topological order at half the mass, charging edges to their heads.
Each summand is at most \(2b\), so each child mass is at most \(0.6M\).
The two masses sum to \(M-q\), where \(q\) is the sum of tail weights over
crossing edges.

\begin{itemize}

\item
  If \(q\le S/8\), give each side \(3S/4\) in turn. Run the left visit keeping the crossing tails once seen. Run the right visit and reverse the modified left play. Keeping a vertex suppresses its subsequent erasures and placements. Every other move retains its parents. Each child ratio is at most \(0.8z\).
\item
  If \(q>S/8\), give child \(i\) budget \(S_i=\max\{S/4,M_i/(z-1/16)\}\). This leaves at least \(S/(16z)\) spare. Without a floor the sum is at most \(S(z-1/8)/(z-1/16)\). With a floor it is at most \(S(1/4+0.6\cdot16/15)\).
\end{itemize}

The budget drops by at most a factor four and the ratio drops by at least
\(1/16\), preserving the invariant.

\textbf{Use the spare memory.} In the second case visit the left once.
Group consecutive right moves greedily into batches of cost at most \(S/(128z)\).
A single move costs at most half this by the invariant. For each batch
run the left visit keeping the external parents needed in that batch. Their
combined weight is at most the batch cost. Perform the batch and reverse
its left preparation, keeping the right configuration. The spare budget
covers every retained parent, even during preparation and cleanup.

For child costs \(T_1,T_2\) there are at most \(1+256zT_2/S\) batches.
In either case the total \(T'\) satisfies

\[  1+T'/S\le C_0(1+z)(1+T_1/S_1)(1+T_2/S_2).\]

Taking logarithms makes the recurrence additive. From initial ratio \(z\)
the binary tree has depth at most \(\lceil16z\rceil\), so the logarithm
is at most \(2^{O(1+z)}\). This proves the bound.

\textbf{From a play to an identity.} Keep the empty clause and its ancestors.
Give each line weight one plus its width. Each premise has width at most
one above its resolvent, so \(m=O(L)\). A line of width \(W\) has a path
to width zero losing at most one literal per step. Hence \(W(W+1)/2\le L\),
giving \(b=O(\sqrt L)\). Thus \(S=Kd\) suffices for large absolute \(K\).
Indeed if \(m>S\) then \(\log(2+m/b)=\Omega(\log(2+L))\). Increasing \(K\)
makes even \(2^{O(1+m/S)}\) at most \(O(\sqrt L)\).

For each clause use one minus its falsity polynomial as truth indicator.
Multiply the indicators of the live lines. Stop the play when it first
reaches the empty clause. The product starts at one and ends at zero. Telescope
the product before each move minus the product after it.

\begin{itemize}

\item
  For an input the difference is its falsity polynomial times the unchanged product, up to sign.
\item
  For an inference the difference vanishes on the Boolean cube, since the unchanged product contains the premises. Expand and reduce powers by \(x^j-x^{j-1}=x^{j-2}(x^2-x)\) for \(j\ge2\). The multilinear remainder vanishes identically by interpolation on the cube, over any field.
\end{itemize}

Every product has degree at most \(S\) and expands into at most \(2^{O(S)}\)
terms. Reduction uses at most \(S\) Boolean multiples per term and never
increases degree. This gives the identity. Build each multiple from its
axiom one variable at a time and add. Even counting the expanded partial
sums at every step only squares an exponential bound. This is an MC proof.

The same argument works for semantic proofs by local predicates. Use their
multilinear truth indicators, charge one plus the number of variables in
each and retain the parameters \(m,b\) above. Bounded scope and bounded
fan-in suffice for the same upper bound in the number of lines. For arbitrary
resolution we charge literals.

For pebbling contradictions, de Rezende et al., Theorem 3.1~\cite{RevNS}
give an exact correspondence between reversible plays and Nullstellensatz
proofs. Here we pebble the supplied \textbf{proof}. Its vertices can assert
overlapping facts about the same variables. The Boolean multiples pay for
those overlaps.

\section*{Contributions and review}
The author directed the investigation and the choice of questions.
OpenAI models contributed mathematical arguments, counterexample
checks and writing. Claude Opus reviewed selected passages for clarity.
An independent AI reader checked the arguments. Independent human
mathematical review is pending.
\appendix
\section{Where must the expensive part live?}\label{where-must-the-expensive-part-live}

The simulation above charges all placements. Suppose instead that we can
identify the operations that cost us time. How many expensive operations
must remain close together?

We can charge only the placements we choose. Mark \textbf{any} \(R\) lifetimes
of the play. For each unmarked lifetime take its ancestors reachable backwards
through unmarked lifetimes alone, including itself. Project this set to
original vertices and induce all original edges on the resulting labels.
Let \(P\) be the maximum black price of the indicated individual target
in these projected graphs, or zero for no targets.

Then

\[              B\le P+O(s f(\max\{1,R/s\})).\]

In particular, mark every occurrence of every label outside \(Y\). Now
\(P\) is at most the maximum individual black price in \(G[Y]\). The estimate
charges a frequently revisited label outside \(Y\) at every placement.
There is no degree assumption.

Here is a way to make projection in the middle of a recursive proof safe.
On the lifetime graph allow an extra operation costing \(P\) scratch places
plus one output place. To produce an unmarked vertex, trace parents backwards,
stopping on any held vertex. Require all reached vertices that are not
held to be unmarked. The same rule works in induced subgraphs with omitted
parents treated as available.

This operation survives restriction of a schedule. Every remaining backward
path avoiding held vertices also avoided them before restriction. Conversely,
whenever a subroutine is used, every omitted parent it needs is already
held by the caller.

This is exactly the condition used in the separator rule. Thus the space
proof of the composition lemma applies verbatim, counting the scratch in
the local price. Ordinary calls for guards and separators still use one
placement after obtaining all their parents.

\textbf{Back to the original graph.} At the outermost level each extra
operation can actually be performed on original labels. Project the unheld
trace, stopping at the held frontier. In the induced graph on its labels
the target costs at most \(P\) by restriction from the full unmarked cone.
Every original parent not in the projection has a held copy, since every
lifetime checks all original parents. Suppress moves on labels already
held, clear temporary pebbles and retain the output. As with ordinary placements
a label stays until its last held copy is released. This argument never
tries to lift a play on labels to one on copies.

Use the profile induction with every time position eligible for cuts, measuring
size by marked lifetimes. For the \(t-1\) pivots take the start positions
of marked lifetimes at ranks \(\lceil ia/t\rceil\) in their list of length
\(a\). There are at most \(a/t\) remaining marks in each gap. The cuts
still delete \textbf{whole} bags.

Use \(M=s\), \(n=\max\{R,s\}\), width at most \(s\) and unrestricted bag
requests. In the base case reserve all at most \(s\) marked vertices by
the separator rule. The rest of any one bag can be produced one at a time
by the extra operation for \(P+s\) places. Add \(P\) once to the induction
budget. The width discount and composition are unchanged.

Consequently, at ratio \(\rho=B/s\) tending to infinity, any marking that
cuts every projected cone\textquotesingle s price below \(B/2\) needs \(s\exp(\Omega(\rho\log\rho))\)
marks, by inversion as in the depth theorem. In particular choose \(Y\)
to consist of labels used at least \(h\) times in an \(N\)-vertex graph.
If \(hN\) is below this threshold, the frequent labels alone still induce
individual black price at least \(B/2\). The conclusion about arbitrary
marks is stronger than a placement count. Even an adversary choosing which
visits to destroy after seeing the entire play must spend that many.

The exponent is attained in order. In the unrestricted one-pass examples
above take the copy count arbitrary and the base graph at \(M\) between
\(q\) and \(2q\). With \(a\) copies the space allowance is of order \(aq\),
the price ratio is of order \(q\) and marking every placement costs at
most \(aq\exp(O(q\log q))\).

\subsection{What must be repeated?}\label{what-must-be-repeated}

A long play could simply repeat useless moves. We show that a large separation
forces many separate intervals in which the player computes hard parts
of the graph from scratch.

For any induced graph \(F\) let \(b(F)\) be the maximum black space needed
for a single vertex in \(F\), ending with that pebble alone. Set \(b(\varnothing)=0\).
This quantity is monotone under deletion by restriction. For our single-sink
graph it equals \(B\), since a black play reaching the sink visits all
its ancestors and can stop and clean up at any such visit.

\textbf{Sharp packing theorem.} Use an empty-to-empty black-white play
of space \(s\) visiting all vertices. For every fixed \(0<\delta<1\), as
\(\rho=b(G)/s\) tends to infinity, the play contains

\[                  \exp(\Omega_\delta(\rho\log\rho))\]

disjoint intervals of moves, each giving an empty-to-empty visiting play
on an induced graph of individual black price at least \((1-\delta)b(G)\).
No degree bound is required.

Consider all closed intervals of configuration indices for which the labels
present somewhere in the interval induce price at least \((1-\delta/2)b(G)\).
Pick one with earliest right endpoint, mark that position and discard all
intervals containing it. Repeat. The chosen intervals are disjoint, and
their right endpoints hit the entire family.

If there are \(l\) such points, mark every lifetime meeting one, at most
\(ls\) lifetimes in all. Each unmarked cone has connected union of intervals
avoiding the points, so its projected price is below the threshold. Apply
the marked bound to a lifetime of a vertex attaining \(b(G)\), which works
by the same single-target argument even in a visiting play. Hence \(\delta b(G)/2\le O(s f(\max\{1,l\}))\),
giving the claimed count.

In each chosen interval remove all labels present at either endpoint. The
remaining labels give an empty-to-empty play by restriction. This loses
at most \(3s\) in price. Indeed every vertex has fewer than \(s\) parents
by its placement or discharge.

Retain the at most \(2s\) removed vertices in topological order, computing
outside parents separately while retaining at most \(s-1\) other parents.
Each outside calculation need only visit ancestors in the remaining graph,
so all deleted parents it needs are already held. With these vertices stored
any other target is available at the remaining individual price in additional
space. This proves the loss bound, absorbed for \(\rho\ge6/\delta\).

The exponent cannot grow faster in general. Take \(M\) between \(q\) and
\(2q\) in the one-pass construction and finish by erasing the sink. Then
\(\rho=\Theta(q)\) and there are only \(\exp(O(q\log q))\) moves in all,
even at total degree three.

The following simpler split retains explicit constants for moderate ratios.

\textbf{Splitting theorem.} Let \(G\) have indegree at most \(d\ge2\).
Take a black-white play of space \(s\) from empty to empty visiting all
vertices. Put \(a=s+d-2\), just \(s\) at indegree two. For every integer
\(j\ge0\) with \(b(G)>ja+2\) there are \(2^j\) disjoint intervals of moves.
Each contains, by restriction, an empty-to-empty play visiting every vertex
of an induced subgraph \(F\) with

\[                        b(F)\ge b(G)-ja.\]

The vertex sets may overlap. Disjointness concerns time.

At a configuration let \(S\) be the set of labels present. Let \(L\) and
\(R\) consist of vertices visited strictly before and after the cut respectively,
\textbf{excluding all labels in \(S\) from both sides}, including all their
other occurrences. Each side starts and ends empty after restriction.

Each contains the parents of all its vertices outside \(S\). Indeed a pebble
lifetime wholly on that side needs its parents there at black placement
or white removal. This argument also works in a subplay on an induced graph.

Put \(z=\max(b(G[L]),b(G[R]))\). Compute \(S\) in topological order, keeping
earlier members. For a parent outside \(S\) choose a side containing it
and compute it at cost at most \(z\), restricting to its ancestors on that
side. Every external parent needed is an earlier member of \(S\). Keep
other parents already obtained, suppressing redundant moves on retained
vertices.

During a parent computation at most \(|S|-1\) separator vertices and \(d-1\)
other parents are retained. Placing a separator vertex takes at most \(|S|+d\)
places. With \(S\) held, any remaining target costs at most \(z\) more.
Hence

\[             b(G)\le |S|+\max(d,z+d-2).\]

Assume \(b(G)>a+2=s+d\). At every cut at least one side therefore has price
at least \(b(G)-a\). Start at the empty configuration and advance to the
\textbf{first} cut with left price at least this threshold. It exists since
the play visits everything and ends empty.

The move into this cut must be a removal. Placement cannot enlarge the
left set, since its vertex is then excluded. But removal cannot shrink
the right set either: every previously eligible vertex still has a later
visit and stays outside the separator. So the right price is still at least
\(b(G)-a\) too.

Split there and recurse on the two induced plays. The shared cut is empty
on each side after restriction. Count moves, so no move belongs to both
halves. This proves the splitting theorem.

\textbf{Consequences.} At indegree two and \(B>4\) append a final removal
if needed and take \(j=\lfloor B/(2s)\rfloor\). Each part has black price
at least \(B/2\) and therefore contains \(\Omega(B\log(2+B))\) distinct
vertices by the general black upper bound. Each of them is placed in that
part. In particular the total number of placements satisfies

\[                T\ge \Omega(B\log(2+B))\,2^j .\]

More generally if a set of labels accounts for fewer than \(2^j\) placements
then one of these expensive intervals avoids it.

The marked estimate above gives a stronger count of visits needed to destroy
all hard cones. The splitting theorem additionally provides disjoint time
intervals with entire restricted plays.

This replaces a median separator with a cut by black price. For background
on separator recursion in a different model see On Treewidth, Separators
and Yao\textquotesingle s Garbling, Section 5~\cite{KKP}.

\section{A direct simulation for uneven recursion}\label{a-direct-simulation-for-uneven-recursion}

Use the modules before degree reduction. Allow any ordered full binary
tree with \(n\) leaves \(X_M\) of common width \(p\). Use the left subtree
as prefix and append one unit with the right subtree as child. Partition
into any \(h\) groups at this join. Charge \(h\) only on the right edge.

Let \(H\) be the largest root-to-leaf charge and \(P=p+H\). The stated
guessing schedule takes \(\Theta(P)\) space. Every enclosing right turn
holds its \(C,R\) pairs throughout the descendant computation. The base
network costs \(\Omega(p)\).

\textbf{Batch theorem.} For integer \(t\ge2\) black space is at most

\[                    O(P(1+t+\log_t n)).\]

For large \(n\) take \(t=\lceil\sqrt{\log n}\rceil\). This gives \(O(P\log n/\log\log n)\),
attained in order by the uniform example \(n=q^q\), \(P=\Theta(p)\), \(B=\Theta(pq)\).
Hence \(B=\Omega(P^2)\) requires \(\exp(\Omega(P\log P))\) leaves. A cheaper
two-color play could still make \(W\) much smaller than \(P\).

Start a batch at a subtree of \(a\) leaves. Expand downwards, stopping
before a child of size at most \(a/t\) or before a right turn taking the
charge since this batch began above \(P/t\). A stopped child starts a fresh
batch. Handle expanded leaves directly. The expanded tree has fewer than
\(t\) terminal nodes, since their original subtrees are disjoint with more
than \(a/t\) leaves each. Each path to such a node costs at most \(P/t\).
Thus \textbf{all expanded right edges together} have charge at most \(P\).

\textbf{Replace the guesses by replays.} Retain the input row of this batch.
Traverse left, then right, then merge. We will store every \(C\) for expanded
right turns in order of \textbf{finishing} the right subtree. For each
such join replay the traversal from the batch input up to the return of
its row \(V\). Read the first parts of the paths to produce the new \(C\)
values. Retain them, clear the temporary data and begin the next replay.

\begin{itemize}

\item
  At a right turn with stored \(C\) values, read \(U\) now to obtain the \(R\) values. Retain those and pass \(U\) into the child. On return, \(V,R\) suffice for the merge.
\item
  At an expanded right turn without stored values, feed the child and release \(U\). This replay stops before requiring that merge. Indeed every expanded right turn whose merge we pass finished earlier and already has its \(C\) values.
\item
  At a stopped right turn retain \(U\) during the recursive call and do both reads on return. A stopped left call simply returns its output row. Each call receives its input and leaves only the required output besides protected data.
\end{itemize}

One final traversal finishes the batch. Shared black pebbles may be held
by union. Besides \(O(P)\) stored values and active \(R\) values, each
batch needs only its input, a constant number of working rows, the sweep
workspace and at most one \(U\) suspended over a stopped call. This is
\(O(P)\) space.

Along any branch there are at most \(\log_t n\) size stops. Each other
stop, \textbf{including the rejected edge}, spends more than \(P/t\) along
a disjoint path portion. There are fewer than \(t\) such stops. Replays
cost time but do not increase this stack bound.

\section{Which equations can the proof remember?}\label{which-equations-can-the-proof-remember}

The support test for Horn inputs detects a contradiction. The same idea
can decide whether \textbf{any given equation} follows in MC when each
input has at most two terms. Here powers matter. Use ordinary polynomials
over a field, with no automatic reduction of powers. Include any Boolean
axioms explicitly.

Fix a finite set of \(N\) allowed monomials containing \(1\) and closed
under divisors. Require every line, including the target, to use only these
monomials. Count \(0=0\) as the empty sum. Write the nonzero inputs as
\(U=\lambda V\) or \(W=0\), where \(U,V,W\) are monomials and \(\lambda\ne0\).
Make the following graph on the allowed monomials.

\begin{itemize}

\item
  Join \(QU\) to \(QV\) whenever both occur in the allowed set, for any monomial \(Q\). Travel in either direction, reading \(\lambda\) forward and \(\lambda^{-1}\) backward. Keep parallel edges and loops.
\item
  Allow a directed step deleting one factor of one variable. This step carries no equation.
\end{itemize}

Mark a vertex if it can reach a multiple of a zero input or a cycle of
reversible edges whose labels multiply to something other than one. The
access path may use deletions. The cycle may not. Why the distinction?
We can multiply a monomial known to be zero, but cannot in general multiply
a derived equality.

\textbf{Criterion.} Send marked vertices to zero. Give each remaining reversible
component a separate basis vector. Send one chosen root to that vector
and every other vertex to the product of labels on a reversible path from
it to the root times that vector. Extend this map linearly. An equation
\(P=0\) is derivable within the set if and only if \(P\) maps to zero.

\textbf{Proof.} The map is well defined since an unmarked component has
no inconsistent cycle. Every allowed monomial multiple of an input maps
to zero. Multiplying a zero-valued monomial by a variable preserves zero
because the product can step back by deletion. This proves necessity.

For sufficiency, each reversible edge equation is available by multiplying
the original input one variable at a time, then normalizing its coefficient.
All intermediate monomials divide its endpoints. Sum the equations along
a path, scaling each by the product of earlier labels to cancel successive
interior terms. A cycle based at \(M\) with product \(a\ne1\) gives \((1-a)M=0\).
Hence \(M=0\). Starting there or at a multiple of a zero input, propagate
zero backwards along the access path. A reversed deletion is precisely
an allowed multiplication.

This derives every marked monomial. On each remaining component the same
cancellation replaces each monomial by its weighted root. The image test
says that all root coefficients then vanish, proving the claim.

For a refutation test just the vertex \(1\). If marked, a simple access
path to a zero multiple or to the first vertex of a simple inconsistent
cycle uses at most \(N\) edges including the cycle. At maximum allowed
degree \(d\), rebuilding each edge as needed costs \(O((d+1)N)\) expanded
monomial occurrences in total. Only a constant number need coexist. The
endpoints of an edge need not be nested, so the degree bound alone does
not give variable space \(d\). This counts the proof. Listing the graph
can cost more. With \(b\) binomial inputs there are at most \(bN\) reversible
edge records and \(dN\) deletions.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}